\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,hmargin=1.05in,top=1.02in,bottom=1.01in,headheight=14pt,headsep=16pt,footskip=27pt]{geometry}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\newtheorem*{thma}{Theorem A}
\newtheorem*{thmb}{Theorem B}
\newtheorem*{thmc}{Theorem C}

\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\newtheorem{rem}[thm]{Remark}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathcal T}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Ann}{\operatorname{Ann}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\sm}{\smallsetminus}
\newcommand{\topm}{\operatorname{top}}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ce}[1]{\left\lceil #1\right\rceil}
\newcommand{\casehead}[1]{\par\smallskip\noindent\textit{#1.}\enspace}

\usepackage{booktabs,enumitem}
\newcommand{\eps}{\varepsilon}
\newcommand{\rank}{\operatorname{rk}}
\newcommand{\Ind}{\operatorname{Ind}}
\title[Additive bases and prescribed deletions]{Additive bases, prescribed deletions\\
and subset sums in finite abelian $p$-groups}

\author{Amir Jafari}
\address{New Uzbekistan University, Tashkent, Uzbekistan}
\date{}

\begin{document}
\begin{abstract}
Let $G$ be a finite abelian $p$-group of exponent $q$ and put $h=q-1$.
How many generating sets guarantee that the subset sums of their union
still cover $G$ after any $d$ deletions? We prove that $h+d+o(h)$ suffice
as $p$ tends to infinity, uniformly in $q$, $d$ and the rank of $G$,
provided the number of cyclic factors of order $q$ is bounded. In this range,
$h+d$ is exact if $d$ is at least a fixed positive fraction of $h$ and
$p$ is sufficiently large. For every prime the same answer holds
when $d\ge h$ or the largest order occurs only once.
For cyclic orders $q_i$ we select $\sum_i(q_i-1)$ labels with
nonzero signed representation counts modulo $p$ at all targets. We determine the exact
threshold for such a selection in $(\Z/q\Z)^2$ when $q>p$. For $p\ge5$
adjoining any number of smaller cyclic factors leaves this threshold unchanged.
We also improve the lower bound for the number of subset sums of fewer than
$2p-2$ bases over the prime field and apply our results to prescribed
boundaries of signed graphs.
\end{abstract}
\maketitle

\section{Introduction}\label{intro}
Take the union of several generating sets of a finite abelian group and remove
some of its elements. Can every target still be written
as a sum of distinct surviving occurrences? The cyclic group of order $q$
already forces at least $q-1+d$ sets if $d$ elements can be lost. Indeed,
each set might consist of the single generator $1$. Our first result shows
that this obstruction determines the answer to first order for a class of
$p$-groups of unbounded rank.

All unions in this paper are multiset unions, and all occurrences are labelled. A list in $G$ is
an \emph{additive basis} if its subset sums, including the empty sum, cover $G$. Write
\[
 G=\bigoplus_{i=1}^n \Z/q_i\Z,\qquad
 q=q_1\ge q_2\ge\cdots\ge q_n>1,\qquad q_i=p^{a_i},
 \qquad N_G=\sum_{i=1}^n(q_i-1).
\]
In the group algebra $\F_p[G]$ let $X^g$ denote the basis element indexed by $g$, so that $X^g
X^u=X^{g+u}$. We call a sublist $J$ of size $N_G$ a \emph{certificate} if
\begin{equation}\label{cert}
       \prod_{j\in J}(X^{v_j}-1)=\lambda\sum_{g\in G}X^g
                         \qquad\text{for some }\lambda\in\F_p^\times .
\end{equation}
Indeed, for each $g$ the coefficient on the left is the sum of $(-1)^{|J|-|S|}$ over sublists
$S\subseteq J$ with sum $g$. The nonzero value in \eqref{cert} ensures that at least one such
$S$ exists. Coverage alone need not yield a certificate. For example, $1,2,4$ cover $\Z/8\Z$ by
subset sums, whereas a certificate in this group has seven labels.

Put $q=p^a$, $h=q-1$, $b=q/p$ and $k_0=|\{i:q_i=q\}|$.
Write $B_G(d)$ for the least number of generating sets whose union always contains
a certificate after any $d$ or fewer deletions. Write $C_G(d)$ for the corresponding
minimum for coverage by subset sums. Repeating the coordinate basis and deleting
copies of the first vector gives $h+d\le C_G(d)\le B_G(d)$.

\begin{thma}[Uniform deletion bound]
Fix an integer $K\ge1$ and $\eps>0$. For all sufficiently large primes $p$, simultaneously for
every $a\ge1$, every $G$ with $k_0\le K$, and every integer $d\ge0$,
\begin{equation}\label{uniformbound}
 h+d\ \le\ C_G(d)\ \le\ B_G(d)\
 \le\ \max\{h+d,\,\ce{(1+\eps)h}+\ce{d/2}\}.
\end{equation}
Consequently $B_G(d)=h+d+o(h)$ as $p\to\infty$, uniformly in the other parameters.
For each fixed $\delta>0$, once $p$ is sufficiently large in terms of $K,\delta$,
\[
                    C_G(d)=B_G(d)=h+d\qquad(d\ge\delta h).
\]
There is no bound on the number of smaller cyclic factors.
\end{thma}

For example, the conclusion holds simultaneously for
$(\Z/q\Z)^3\oplus(\Z/b\Z)^u$ for all $u\ge0$ and all $a\ge2$.
At $d=0$ it gives $(1+o(1))h$. The direct subspace count in
Theorem~\ref{curve} gives $\ce{4h/3}$ for $u=0$ and $\ce{3h/2}$
for $u>0$. The limit here is in
the prime, even when the exponent also varies.

\subsection{The prime field}
For a vector list $E=(v_i)$ in $\F_p^n$ write
\[
 \Sigma(E)=\Big\{\sum_{i\in I}v_i:I\subseteq E\Big\},\qquad
 \Sigma(E;A)=\Big\{\sum_i a_iv_i:a_i\in A_i\Big\},
\]
where $I$ denotes a set of labels and the coefficient sets $A_i\subseteq\F_p$
are nonempty. A pair is a set of two distinct residues. Put
$c_n(p)=C_{\F_p^n}(0)$, equivalently the least number of vector space
bases guaranteeing coverage. We obtain a more precise form of the prime-field
case of Theorem A, including exact results in small dimensions.

\begin{thmb}[Fixed dimension]
For every fixed $n\ge2$,
\[
                         c_n(p)=(1+o(1))p\qquad(p\to\infty).
\]
More precisely, fix $\delta>0$ and set $L=\ce{(1+\delta)p}$.
For all sufficiently large primes $p$, from any union of $m\ge L$ bases
delete at most $m-L+1$ labels. There is a set $J$ of $n(p-1)$ surviving
labels forming a certificate such that $\Sigma(J;A)=\F_p^n$ for every assignment of pairs to $J$.
For odd primes $c_2(p)=c_3(p)=p$, and $c_4(3)=c_5(3)=3$.
In these exact cases the assertion about deletion and pairs holds with $L=p$.
\end{thmb}

The order of the choices is important. After any allowed loss we can
fix $J$ before seeing the pairs or the target. Arbitrary fixed values on
the other surviving labels merely translate the target.

\subsection{Bounds at every prime}
There are two situations in which we can attain the cyclic lower bound
without any restriction on the prime or the rank.

\begin{thm}\label{main}
Put $h=q-1$. Delete any $h$ or fewer labels from the union of $2h$
generating sets of $G$. The surviving list contains a certificate. After the deletions one can
choose $J$ once and for all, so that \eqref{cert} continues to hold, with possibly different
$\lambda$, under every simultaneous change
\begin{equation}\label{robust}
      v_j\longmapsto u_jv_j+p w_j,\qquad p\nmid u_j,\quad w_j\in G
                   \qquad(j\in J).
\end{equation}
\end{thm}

Even for coverage, $2h-1$ sets need not suffice after $h$ deletions and $2h$ sets need not
suffice after $h+1$ deletions. For any given $G$ this follows by repeating a coordinate basis
and deleting copies of its first vector. The surviving first coordinates then miss $q-1$. Thus
the bound is sharp separately for each group.

If the largest cyclic order occurs only once, we can treat every loss budget. Write
$\exp(0)=1$.

\begin{thm}\label{single}
Let $G=\Z/q\Z\oplus H$ with $\exp(H)\mid q/p$. Then any $h$ generating sets contain a
certificate. Consequently, for each $d\ge0$, exactly $h+d$ generating sets are needed to
guarantee a certificate after any $d$ deletions. This number is also exact for coverage.
\end{thm}

For instance, eight generating sets suffice for $\Z/9\Z\oplus(\Z/3\Z)^m$, independently of $m$.
The assertion with deletions follows from the assertion without them, since at least $h$ sets
remain untouched. Necessity is the coordinate example above.
For $(\Z/q\Z)^2$ with $q>2$, even $h$ bases need not cover the group
\cite{ALM,Z}. For $q>p$ we determine the full certificate threshold
\[
 B_{(\Z/q\Z)^2}(d)=h+\max\left\{d,\ce{\frac{(p-1)p^{a-2}+d}{2}}\right\}
\]
in Theorem~\ref{curve}. More generally, if $p\ge5$ the same formula holds
for \emph{every} $G$ with $k_0=2$ (Theorem~\ref{two}). The key is that a
failure of selection would already occur in a quotient with at most two
smaller factors. We can then fill the smaller factors using disjoint
linear combinations while keeping enough labels for the plane. This
exact result does not depend on the strong Alon--Tarsi results used for
Theorems A and B.
The extra term in the formula is forced by a vanishing coefficient.
It need not obstruct coverage by a particular list.

\subsection{Below the threshold for coverage}
When too few bases are available to cover the space we can still bound the
number of sums from below.

\begin{thmc}[Number of sums]
Let $p$ be odd, put $h=p-1$, and let $1\le s\le2h$. Write $\alpha_s$
for the positive root of
\begin{equation}\label{root}
             s\alpha_s^2+(h-2)\alpha_s=h-1 .
\end{equation}
For a union $E$ of $s$ bases in $\F_p^n$,
\[
                   |\Sigma(E)|\ge p^{\alpha_s sn/h}.
\]
The same bound holds for $\Sigma(E;A)$ when $E$ is a union of $m$ bases,
each coefficient set has at least $\ell$ entries and $s=m(\ell-1)$.
\end{thmc}

For $s=2h$ the exponent is $n$. For $s<2h$ we have $\alpha_s>1/2$,
improving the exponent $sn/(2h)$ of Keevash \cite[Corollary 1.5]{K}.
At $s=h$ the proportion $\alpha_h$ tends to $(\sqrt5-1)/2$.
For small $s$ one should also take the elementary bound $\ell^n$ from
a single basis, with $\ell=2$ for subset sums.
The degree estimate behind Theorem C (Theorem~\ref{quadratic})
holds for arbitrary lists. Its proof uses neither the strong Alon--Tarsi
conjecture nor the inputs to Theorem B.

\subsection{Background and comparison}
Jaeger, Linial, Payan and Tarsi \cite{JLPT} conjectured that a bounded number of bases of
$\F_p^n$ suffices for coverage, with a bound independent of $n$. Alon, Linial and Meshulam
\cite{ALM} obtained a logarithmic dependence on the dimension and studied the connection with
permanents. Gao \cite{Gao} used group rings for finite abelian $p$-groups, and Arsovski
\cite{Ars} obtained a generating-set bound for general finite abelian groups by Fourier
analysis. Other approaches treat vectors with small supports \cite{EJLT} or allow a larger
coefficient set \cite{NPT}. For $p=3$, Yu \cite{Yu} proved that four bases suffice.

Keevash \cite{K} and Zhou \cite{Z} proved that $2p-2$ bases of $\F_p^n$ contain an additive
basis of size $(p-1)n$. Zhou proved the stronger assertion with $p-1$ deletions. For an abelian
$p$-group of exponent $q$, Zhou's Theorem~2 gives \eqref{cert} and \eqref{robust} after $q-1$
deletions from $2q+q/p-3$ direct-sum bases. A direct-sum basis consists of generators of cyclic
factors in some direct-sum decomposition. The block argument in \cite[proof of Theorem~2]{Z}
uses that each block reduces to a basis of $G/pG$, and a generating set contains such a block.
The saving in Theorem~\ref{main} is $q/p-1$ blocks for $q>p$. For instance, at exponent nine the
bound drops from eighteen sets to sixteen while allowing the loss of any eight labels.

The level argument of Claude \cite{C} gives coverage from $2q-2$ generating sets even after one
deletion. Its polynomial form \cite[Theorem~6.1]{C} gives a selection in a uniform truncation
under the count $2(q-1)s-1$ outside each subspace of codimension $s$. We use the level
decomposition and its descent, with possibly different truncation orders. An exchange of factors
at the last quotient gives Theorem~\ref{main}. Combining a plane criterion with exchanges in
filtered spaces gives Theorem~\ref{single}.

The strong Alon--Tarsi conjecture of DeVos \cite{DeV} asks to remove
a basis from a union of $p$ bases in characteristic $p$, leaving a product
nonzero modulo $p$th powers. The deleted basis is part of the conclusion.
For Theorem B we need to avoid prescribed labels. We turn the deletion
results of \cite{Strong} into a selection on the survivors by completing a
deficient independent set and exchanging a factor. A sampling argument
then transfers the result from $p$ to all powers of $p$. A separate
construction inside a subspace deals with the smaller cyclic factors.
It is this step that removes the dependence on the rank in Theorem A.

For Theorem C we follow the approach to products of linear forms in
\cite{K,JM}. A bound on degrees in quotients gives a quadratic inequality
for the length of a nonvanishing product. To pass from products to sums
at unequal orders, we use the base-$p$ digits of the exponents of one
surviving monomial (Proposition~\ref{digits}).

In the applications one wants to prescribe some coefficients before
the target is given. With a totally unimodular matrix, a common step
in the coefficient progressions leads to a covering result for every
modulus. Signed incidence matrices allow a different unit difference
on each selected edge at odd prime powers. There the selection consists
of $h$ frame bases, and every other edge value may be fixed in advance.
We compare these hypotheses with those in \cite{Signed,Circular} in
Section~\ref{graphs}.

\subsection{A reduction to dimension two}
Throughout, $k$ denotes a field of characteristic $p$, $q=p^a$, $h=q-1$ and $b=q/p$. On an
$n$-dimensional space $V$ put
\[
 \T_q(V)=\Sym(V)/(v^q:v\in V)
         =k[x_1,\ldots,x_n]/(x_1^q,\ldots,x_n^q)
\]
in any basis. For a list $E=(v_i)$ a \emph{top selection} is a set $S$ of $hn$ labels with
$P_S=\prod_{i\in S}v_i\ne0$ in $\T_q(V)$. The word top refers to the largest nonzero degree of
the algebra. Its homogeneous component in that degree is spanned by $\topm_V=(x_1\cdots x_n)^h$.

Write $m_E(W)=|\{i:v_i\notin W\}|$ for $W\le V$. We call $W$ a flat of the list if it is spanned
by the labels it contains. Projection to $V/W$ followed by removal of zero vectors gives the
list $E/W$. A \emph{plane quotient} will mean $E/W$ for a flat $W$ of codimension two. Its
directions are the one-dimensional subspaces occupied by its members.

\begin{thm}[Plane reduction]\label{local}
Suppose $n\ge2$ and $q>2$. Assume
\begin{equation}\label{high}
 m_E(W)\ \ge\
 \begin{cases}
 h &\text{if }\codim W=1,\\
 2h(s-1)&\text{if }\codim W=s\ge3 .
 \end{cases}
\end{equation}
Then $E$ has a top selection if and only if every plane quotient has one.
\end{thm}

The necessity holds without the counts. For sufficiency the main difficulty is that a choice in
a quotient may use labels that we need to finish a product in the kernel. We handle this
conflict by exchanging pairs of labels with the same image up to scaling. Their difference,
after normalization, lies in the kernel.

In a plane we give both a numerical test and, near the threshold over $\F_p$, a description of
precisely how a selection can fail. In particular put
\begin{equation}\label{constants}
 c_m=b-\fl{\frac{b+1}{m-1}}\quad(3\le m\le p+1),
 \qquad c_{\rm all}=c_{p+1}=
 \begin{cases}1 & a=1,\ p>2,\\ (p-1)p^{a-2}&a\ge2.\end{cases}
\end{equation}

\begin{thm}[Subspace counts]\label{counts}
Let $q>2$ and $n\ge2$. Under \eqref{high}, it suffices that each plane quotient have at least
$2h+c_{\rm all}$ labels. In any particular plane quotient with at most $m$ directions one may
replace $c_{\rm all}$ by $c_m$. Each plane bound is best possible over fields of characteristic
$p$ taken together. The unrestricted bound is sharp over $\F_p$.
\end{thm}

For $q=p>2$, this gives $2(p-1)(s-1)+1$ at $s=2$ and $2(p-1)(s-1)$ at $s\ge3$, compared with
$(2s-1)(p-1)$ in \cite[Corollary~5]{Z}. At $q=2$ a top selection is simply a basis, and the
hyperplane condition suffices. At $q=25$ the plane counts are $52$ without restrictions, $51$
for four directions and $50$ for three. Only the codimension-two test depends on the number of
directions.

\subsection{Plan of the paper}
Section~\ref{filtration} develops the selection argument for unequal orders.
Section~\ref{completion} proves Theorem B and Sections~\ref{uniform}
and~\ref{small} deduce Theorem A. Sections~\ref{binary}--\ref{loss}
give the plane reduction, its sharp examples and the exact deletion
formula. Sections~\ref{lists} and~\ref{support} pass from surviving
products to coefficient sets and prove Theorem C. Finally we treat
progressions for totally unimodular matrices and pairs of residues for
signed incidence matrices in Sections~\ref{progressions} and~\ref{graphs}.

\section{Selection with unequal truncation orders}\label{filtration}
\subsection{The filtration}
Give a finite-dimensional $k$-space $V$ a filtration $0=F_0\le F_1\le\cdots\le F_a=V$. We use
the algebra
\[
        \T(V)=\Sym(V)/(v^{p^i}:v\in F_i,\ 1\le i\le a).
\]
Take a basis adapted to the filtration and assign each basis vector first appearing in $F_i$ the
weight $p^i-1$. Frobenius shows that the ideal is generated by the corresponding powers of the
basis variables. Hence the monomials with exponents bounded by the respective weights form a
basis. Write
\[
 D(V)=\sum_{i=1}^a(p^i-1)(\dim F_i-\dim F_{i-1})
\]
for the top degree and $\eta(V)$ for the least weight when $V\ne0$. For this filtration a top
selection has $D(V)$ labels and nonzero product in $\T(V)$. Let $\topm_V$ be the product of the
basis variables to their weights.

A subspace $U$ and its quotient inherit the intersection and image filtrations, respectively. A
basis of $U$ adapted to the intersections extends to a basis of $V$ adapted to the filtration,
by extending at each step modulo the preceding space. With these bases $\T(U)$ embeds in
$\T(V)$, projection induces a map onto $\T(V/U)$, and
\begin{equation}\label{addD}
                 D(V)=D(U)+D(V/U).
\end{equation}
In fact the multiset of weights of $V$ is the union, with multiplicities, of those of $U$ and
$V/U$. Thus at most $D(U)$ factors of a nonzero product can lie in $U$. If a product on a list
in $U$ survives and a disjoint product survives modulo $U$, the combined product survives. Its
component of least degree in the variables of $U$ is the tensor product of the two indicated
nonzero elements.

For $G$ as in the introduction, take $V=G/pG$ and let $F_i$ be the image of the elements killed
by $p^i$. In the coordinates of a cyclic decomposition this is precisely the span of the axes
with $q_j\le p^i$. The group-algebra description behind this choice goes back to the method of
Olson \cite{Ols}.

\begin{lem}\label{algebra}
A list of $N_G$ elements of $G$ satisfies \eqref{cert} if and only if its reductions form a top
selection in $\T(G/pG)$. Every certificate has the invariance \eqref{robust}.
\end{lem}
\begin{proof}
For cyclic generators $e_i$ set $x_i=X^{e_i}-1$. Since $x_i^{q_i}=0$ and the $x_i$ generate the
algebra, comparison of dimensions gives
\[
       \F_p[G]=\F_p[x_1,\ldots,x_n]/(x_i^{q_i}:1\le i\le n).
\]
The linear part of $X^v-1$ in these variables is the reduction of $v$. At length $N_G$ every
term using a component of higher degree vanishes. Finally
\[
     \prod_i x_i^{q_i-1}
       =\prod_i\left(\sum_{j=0}^{q_i-1}X^{j e_i}\right)
       =\sum_{g\in G}X^g ,
\]
by the identity $(T-1)^{q_i}=T^{q_i}-1$. The changes \eqref{robust} scale each linear part by a
nonzero scalar.
\end{proof}

\begin{lem}[Subproducts, cf.\ {\cite[Lemma~6.2]{C}}]\label{span}
The subproducts of a top selection span $\T(V)$. Consequently a top selection exists in every
quotient with its induced filtration.
\end{lem}
\begin{proof}
In adapted coordinates with weights $h_i$, substitute $x_i+z_i$ for $x_i$, truncating both
variables at $h_i+1$. This defines a homomorphism by Frobenius. If $P_S=\lambda\prod_i
x_i^{h_i}$ with $\lambda\ne0$, compare the coefficients of $\prod_i z_i^{h_i-\alpha_i}$ for
$0\le\alpha_i\le h_i$. On the left we get a linear combination of subproducts. On the right we
get
$\lambda\prod_i\binom{h_i}{\alpha_i}x_i^{\alpha_i}$, a nonzero multiple of the indicated
monomial since $\binom{p^j-1}{u}=(-1)^u$ in $k$. Projecting these spanning elements to the
quotient and taking its top component proves the last assertion.
\end{proof}

For an integer $s\ge1$ let $\rho_s(E)$ be the maximum size of a sublist
partitionable into $s$ independent sets.

By the matroid union theorem \cite{Ed},
\begin{equation}\label{unionnumber}
             \rho_s(E)=\min_{X\le V}\bigl(m_E(X)+s\dim X\bigr),
\end{equation}
where the minimum includes $V$. We say $E$ has
\emph{density at most $s$} if $\rho_s(E)=|E|$, equivalently
$|E\cap X|\le s\dim X$ for every subspace $X$.

\subsection{The level argument}
We use the level construction of \cite[Lemmas~4.1 and 6.2, proof of Theorem~6.1]{C}.
We will keep all the chosen labels of a quotient product, even when its
degree is below the top degree. This extra freedom will be used in
Section~\ref{support}.

\begin{lem}\label{levels}
There is a flat $W$ of $E$ such that $E/W$ is the disjoint union of two lists with nonzero
products in $\T(V/W)$. Every sublist with nonzero product in $\T(V/W)$
can be extended, keeping its labels, by exactly $D(W)$ further labels
to a nonzero product in $\T(V)$. In particular, a top selection lifts to
a top selection.
\end{lem}
\begin{proof}
Assign each label a level from $0$ to $|E|$. For $j\ge0$ write $S_j$ for the labels below level
$j$, $W_j$ for their span, and $T_j=S_{j+2}\sm S_{j+1}$ for level $j+1$. Among assignments
satisfying
\[
                 P_{T_j}\ne0\quad\text{in }\T(V/W_j)\qquad(j\ge0)
\]
maximize the sum of the levels. Giving every label level zero is feasible. Choose an empty level
$t$, so $S_t=S_{t+1}$. The labels above it split according to parity. Each part has nonzero
product modulo $W_t$. Indeed combine $T_j,T_{j+2},\ldots$ by descending induction, using
$W_j+\Span T_j\subseteq W_{j+2}$ and the product observation after \eqref{addD}. In particular
no label above $t$ belongs to $W_t$. Take $W=W_t$.

For $j<t$, adding any label of $S_{j+1}$ to $T_j$ kills its product modulo $W_j$. Otherwise we
could raise that label to level $j+1$. Every other constraint loses a factor or projects out a
smaller subspace, or stays the same. In $V/W_j$ take adapted coordinates $y$ for $W_{j+1}/W_j$
and complete them by $z$. Since every $y$ variable kills $P_{T_j}$, we have
\[
                     P_{T_j}=\topm_{W_{j+1}/W_j}F(z),\qquad F\ne0 .
\]
Choose a monomial $z^\beta$ of $F$ with nonzero coefficient.
Replace $z_i$ by $z_i+u_i$ with $u_i$ truncated at the same power of $p$
as $z_i$. Frobenius makes this substitution well defined. By homogeneity,
the coefficient of $u^\beta$ is a nonzero multiple of $\topm_{W_{j+1}/W_j}$.
Expanding the linear factors instead expresses that coefficient as a linear
combination of subproducts of $T_j$ of degree $D(W_{j+1})-D(W_j)$.

Start with the chosen sublist modulo $W_t$ and descend from $j=t-1$ to $0$.
The current labels lie outside $S_{j+2}$ and their product survives modulo
$W_{j+1}$. Multiplication by $\topm_{W_{j+1}/W_j}$ modulo $W_j$ gives a
nonzero product by \eqref{addD} and the observation following it.
Some subproduct in the linear combination therefore works. Its labels
are new, and the enlarged list lies outside $S_{j+1}$ as required for
the next step. The degrees added sum to $D(W_t)$.
\end{proof}

\begin{prop}\label{mixed}
A top selection exists if every proper flat $W$ satisfies
\begin{equation}\label{mixedcount}
             m_E(W)\ge 2D(V/W)-\eta(V/W).
\end{equation}
\end{prop}
\begin{proof}
Use Lemma~\ref{levels} and put $U=V/W$. The zero quotient is immediate. In the partition of
$E/W$, if the first product has degree below $D(U)$, the second has more than $D(U)-\eta(U)$
factors. By \eqref{addD} it spans $U$. Only multiples of $\topm_U$ are killed by every linear
form, as one sees in adapted coordinates. Some factor therefore transfers from the second
product to the first while preserving nonvanishing of both. Repeat until the first product
reaches degree $D(U)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Each generating set spans $G/pG$ after reduction. In codimension $s$ at least $2hs-h$ labels
survive outside the flat. If the quotient weights are $h_1\ge\cdots\ge h_s$, then
\[
      2D(V/W)-\eta(V/W)=2\sum_{i<s} h_i+h_s\le(2s-1)h .
\]
Apply Proposition~\ref{mixed} and Lemma~\ref{algebra}.
\end{proof}

\begin{lem}[Prescribing independent labels]\label{insert}
Suppose a list contains a top selection. For any independent sublist
$U$ it contains a top selection including $U$.
\end{lem}
\begin{proof}
Secure all labels of $U$ already present in the selection. Insert the
missing labels of $U$ one at a time, securing each on insertion. For the next label $y$,
choose a constant derivation $\partial$ with $\partial(y)=1$ annihilating all previously
secured labels. It descends to $\T(V)$ since $\partial(v^{p^i})=0$ for $i\ge1$.
If $P$ is the current product of degree $D(V)$, then $yP=0$, so
$0=\partial(yP)=P+y\partial(P)$. Some summand of $y\partial(P)$ is nonzero and gives the exchange.
\end{proof}

Thus in every certificate existence result we may require the selection
to contain any prescribed surviving sublist independent modulo $pG$.
For instance, one may first choose a surviving basis of $G/pG$
and extend its labels to the certificate.

\section{Completing a product below top degree}\label{completion}
In this section $B(V)=\T_p(V)$ and $T=n(p-1)$.
We call a top selection in $B(V)$ an \emph{Alon--Tarsi basis}.
A \emph{successful deletion} is a basis whose removal leaves a nonzero
product in $B(V)$, possibly of degree less than $T$. Write $\mathsf{AT}(k,n)$
for the assertion that every union of $p$ bases of $k^n$ has a successful deletion.

We use the following results of \cite{Strong}. In the revised version they
are Theorems A, B and C. The general rank-three and fixed-dimension
statements already appear in the first version.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\mathsf{AT}(k,n)$ holds for $n\le3$ and for $p=3$, $n\le5$.
\item For fixed $n$ and $0<\eps<1$, once $p$ is sufficiently large, every
spanning list with at most $(1-\eps)p\dim X$ labels in each subspace
$X$ has a successful deletion.
\end{enumerate}
The short argument below converts the missing degree in (ii) into a cost
in additional bases. It also handles an arbitrary missing label.

\begin{lem}\label{completebases}
Let $1\le m\le p$. Suppose every union of $m$ bases of $V$ admits a
successful deletion. Set
\[
                       R=m+n(p-m)=p+(n-1)(p-m).
\]
Every list $C$ with $\rho_R(C)\ge Rn-1$ contains an Alon--Tarsi basis.
\end{lem}
\begin{proof}
Choose $Rn-1$ labels partitioned into $R$ independent sets. All but one
are bases, and the remaining set needs one new vector $g$ to complete it.
Order the bases with this completed basis first. In the union of the first
$m$ bases choose a successful deletion containing $g$, as follows.
If the deletion $I$ misses $g$, write $g=\sum_{a\in I}\lambda_a a$.
Expand the factor $g$ in the surviving product, as in the single-label exchange of \cite{Strong}. A nonzero term gives
an $a$ with $\lambda_a\ne0$ such that replacing $a$ by $g$ in $I$ keeps
both the basis and the nonzero product properties. The product left over has degree $(m-1)n$ and
uses only labels of $C$.

A nonzero homogeneous element of $B(V)$ of degree below $T$ can be
multiplied by some member of any given basis without becoming zero.
In the coordinates of that basis some surviving monomial has an exponent
less than $p-1$, and multiplication by that variable preserves its
coefficient. Take one such factor from each of the remaining $n(p-m)$
bases. The final degree is $T$.
\end{proof}

\begin{proof}[Proof of Theorem B]
Fix $n$ and $\delta>0$. Choose $0<\eps<1$ with $(n-1)\eps<\delta$ and
put $m_0=\fl{(1-\eps)p}$. For all sufficiently large primes, input (ii) above
gives the hypothesis of Lemma~\ref{completebases} for $m_0$ bases. Then
\[
                 R=p+(n-1)(p-m_0)\le p+(n-1)(\eps p+1)\le(1+\delta)p .
\]
In general, whenever $m\ge L\ge R$, the list $C$ left after at most
$m-L+1$ deletions from $m$ bases satisfies, for every subspace $X$ of
codimension $c\ge1$,
\[
        |C\sm X|\ge mc-(m-L+1)=Lc-1+(m-L)(c-1)\ge Rc-1.
\]
Thus $\rho_R(C)\ge Rn-1$ by \eqref{unionnumber}, and the lemma gives
an Alon--Tarsi basis using only surviving labels.
By Lemma~\ref{algebra} this is a certificate. Subtracting one element of
each pair from the corresponding coefficient set leaves a choice between
zero and a nonzero scalar. The assertion on pairs follows from \eqref{robust}.

For the lower bound we give the construction of
\cite[pp.~204, 210]{ALM} over $\Z/q\Z$ for any $q>2$.
In the plane with coordinate basis $x,y$ take $q-1$ bases as follows.
\[
    q-3\ \text{copies of }\{x,y\},\qquad
                \{x,x+y\},\qquad\{y,-x+y\}.
\]
For a subset sum to have second coordinate zero, the two diagonal vectors
must both be chosen or both omitted. Indeed the second coordinate before
reduction is between zero and $q$, and there are only $q-2$ copies of $y$.
The diagonals then contribute zero to the first coordinate, which cannot
reach $-1$ with the $q-2$ copies of $x$. Adjoining generators for the
other cyclic factors gives $C_G(0)\ge q$ whenever $k_0\ge2$ and $q>2$.
Taking $q=p$ proves the required lower bound. Input (i) together with
Lemma~\ref{completebases} at $m=p$ gives the claimed exact values,
including the deletion assertion with $L=p$.
\end{proof}

\begin{cor}[Multiplicity of representations]
Suppose $n\le3$, or $p=3$ and $n\le5$. For a union of $p$ bases in $\F_p^n$
with arbitrary pairs on all labels, every target has at least $2^n$
labelled representations. This is sharp.
\end{cor}
\begin{proof}
Choose a successful deletion by (i). Each of the $2^n$ assignments on this basis
extends to a representation by Lemma~\ref{algebra} on its complement,
with the target translated by the assigned sum. For zero with lists
$\{0,1\}$ on $p$ identical bases, each coordinate must be chosen either zero
or $p$ times, giving equality.
\end{proof}

In particular three bases of $\F_3^5$ give at least $32$ representations
of every target for every assignment of pairs. In each of the exact cases
of Theorem B we also have
\[
         B_{\F_p^n}(d)=C_{\F_p^n}(d)=p-1+\max\{1,d\}.
\]
Indeed for $d\ge1$ take $m=p-1+d$ and $L=p$ in that theorem.

\section{From a prime to all its powers}\label{uniform}
Passing to a power of a polynomial repeats labels. The following elementary
form of the product-ideal description, cf.\ \cite[Theorem 2.2]{BTX}, removes
the repetitions. We give the argument in arbitrary characteristic.

\begin{lem}\label{productspan}
For $D\ge0$ a homogeneous $H\in\Sym^D(V)$ lies in the span of products of
$D$ distinct labels from $E$ if and only if
\[
                  H\in (W)^{\max(0,D-m_E(W))}\qquad(W\le V),
\]
where $(W)$ is the ideal generated by $W$. Thus for a second list $A$ of
length $D$, the inequalities $m_A(W)\le m_E(W)$ for all $W$ suffice to put
$\prod_{v\in A}v$ in this span.
\end{lem}
\begin{proof}
Necessity follows by counting the factors in $W$. For sufficiency ignore
zero labels and induct on the number of labels. The cases $D=0$ and $E$
empty follow directly, using $W=0$ in the latter case.

Choose a label $e$ and set $E'=E\sm\{e\}$. Reduce $H$ modulo $e$.
Every subspace downstairs comes from a subspace containing $e$ with
the same outside count for the projected list $E'$. By induction lift
an expression for the reduction and subtract it from $H$. The remainder
$eQ$ still satisfies every ideal condition. In coordinates starting with
a basis of $W$, multiplication by $e$ increases the least degree in the
$W$-variables by one if $e\in W$, and by zero otherwise. In the latter
case $m_{E'}(W)=m_E(W)-1$. Hence $Q$ satisfies the conditions for
$E'$ at degree $D-1$. Apply induction again and multiply by $e$.
\end{proof}

Let $\ell=\ell_K(p)$ be the least number of bases guaranteeing a top selection
in $\T_p$ in every dimension $1\le r\le K$ over $\F_p$. Existence follows from Proposition~\ref{mixed}. Then
$\ell/(p-1)\to1$ by Theorem B, taking the maximum of finitely many
thresholds. Dimension one needs $p-1$ bases. The proof uses the nonzero
top coefficient, which is stronger than coverage alone. Put
\[
 t=\frac{q-1}{p-1},\quad
 \Delta=K\sqrt{\ell(K^2+1)\log p},\qquad
 w_0=\ce{t(\ell+\Delta)}.
\]

\begin{prop}\label{transfer}
A union $E$ of $m\ge w_0$ bases of $\F_p^r$, $1\le r\le K$, has a top
selection in $\T_q$. Uniformly in $a$, $w_0/h\to1$ as $p\to\infty$.
\end{prop}
\begin{proof}
Sample $\ell$ of the $m$ bases independently and uniformly with replacement,
giving a list $S$. For $W<V$ let $\mu_W=m_E(W)/m\ge1$. The outside
counts per draw lie in $[0,K]$. By Hoeffding's inequality \cite{H},
\[
 \Pr\{m_S(W)>\ell\mu_W+\Delta\}
 \le \exp(-2\Delta^2/(\ell K^2))=p^{-2(K^2+1)}.
\]
There are at most $p^{r^2}$ subspaces, by listing $r$ spanning vectors with
zero padding. Thus some sample satisfies $t m_S(W)\le
t(\ell+\Delta)\mu_W\le m_E(W)$ for all proper $W$.

Choose from $S$ a product $P$ of degree $r(p-1)$ with nonzero coefficient
$\alpha$ at $(x_1\cdots x_r)^{p-1}$. In $P^t=\prod_{j=0}^{a-1}P^{p^j}$ the coefficient at
$(x_1\cdots x_r)^h$ is $\alpha^t$. Indeed the first factor must contribute
exponents congruent to $p-1$ modulo $p$, so its degree forces them all
to equal $p-1$. Remove these exponents, divide by $p$ and repeat.
The list of factors of $P^t$ has outside counts at most $t m_S(W)$.
Lemma~\ref{productspan} now gives a product on distinct original labels with nonzero
top coefficient. Finally $\Delta/(p-1)\to0$ and $t/h=1/(p-1)$.
\end{proof}

For $K=3$ and odd $p$, one can take $\ell=p$ by Theorem B.
Thus $w_0-h=O(q\sqrt{\log p/p})$. The cost of including smaller factors
in Proposition~\ref{mixedtransfer} below is only $O(q/p)$ in this case.

\section{Arbitrarily many smaller cyclic factors}\label{small}
A basis of the ambient space may miss a given hyperplane entirely.
We first show how to build a basis inside it while using each label at most
once. All linear combinations below have coefficients in the ground field.

\begin{lem}\label{triple}
Let $H$ be a hyperplane of $V$. From three labelled bases of $V$ one can
form a basis of $H$ by linear combinations on pairwise disjoint sets of
labels. For a subspace of codimension $j$, $3^j$ bases suffice.
\end{lem}
\begin{proof}
The zero-dimensional target is immediate. Write $H=\ker f$. In each input
basis keep its members in $H$, and normalize each remaining member $v$ to
$v/f(v)$. If these normalized members are $z_1,\ldots,z_s$, take
\[
                       z_2-z_1,\ z_3-z_2,\ \ldots,\ z_s-z_{s-1}.
\]
Together with the kept members these form a basis of $H$. Indeed the
differences span the kernel of the coordinate sum on the outside block and
the two blocks use disjoint parts of a basis.

On the disjoint union $A$ of the three resulting bases put an edge between candidates
sharing an original label. This graph $\Gamma$ is a disjoint union of paths
and isolated vertices. Let $M$ be the vector matroid of the candidates,
of rank $r=\dim H$. We use the matroidal Hall theorem of Aharoni and Berger
\cite[Theorem 4.5]{AB}. A simplicial complex $\mathcal C$ on $A$
contains a basis of $M$ if the following holds for every $Y\subseteq A$.
\[
                \eta_{\mathrm{top}}(\mathcal C[Y])\ \ge\ r-\rank_M(A\sm Y).
\]
Here $\eta_{\mathrm{top}}$ is connectivity plus two, with value zero for the complex on
no vertices and infinity for a contractible complex.

Take $\mathcal C=\Ind(\Gamma)$, the complex of independent vertex sets.
For a disjoint union $J$ of paths on $s'$ vertices,
$\eta_{\mathrm{top}}(\Ind J)\ge s'/3$. To see this, an isolated vertex gives a cone.
Otherwise take a leaf and its neighbor $v$. The independence complex
is the union of $\Ind(J-v)$, a cone at the leaf, and the cone at $v$ on
$\Ind(J-N[v])$, where $N[v]$ is the closed neighborhood. Their intersection
is $\Ind(J-N[v])$. Thus the union has the homotopy type of the suspension
of the intersection, increasing $\eta_{\mathrm{top}}$ by at least one. If no vertices
remain the two cones are disjoint and $\eta_{\mathrm{top}}=1$. Induction works since
$|N[v]|\le3$.

Apply this bound to $\Gamma[Y]$. Each of the three candidate bases has
at least $r-\rank_M(A\sm Y)$ members in $Y$. Therefore
$\eta_{\mathrm{top}}(\mathcal C[Y])\ge |Y|/3\ge r-\rank_M(A\sm Y)$, as required.
For codimension $j$ follow a flag, grouping bases in threes at each step.
The supports stay disjoint.
\end{proof}

\begin{prop}\label{mixedtransfer}
For a filtered space over $\F_p$ with at most $K$ axes of order $q$ and the rest
of orders at most $b$, a top selection is guaranteed by $w$ bases, where
\[
                         w=w_0+2\cdot3^K(b-1).
\]
The bound includes spaces in which no axis has order $q$.
\end{prop}
\begin{proof}
Let $U=F_{a-1}$ and $j=\codim U$. The first $w_0$ bases project to spanning
lists in $V/U$. Extract a basis from each and apply Proposition~\ref{transfer}
in this quotient of dimension $j\le K$, using the empty product if $j=0$.

If $U\ne0$, then $b\ge2$. The remaining bases yield $2(b-1)$ bases of $U$
on disjoint supports by Lemma~\ref{triple}. In every quotient of $U$ of
dimension $s$ these bases have at least $2(b-1)s$ nonzero images, at least
twice the top degree there. Thus Proposition~\ref{mixed} gives a top
selection in $U$. Take the empty selection if $U=0$. Multiply in $\T(V)$ by the lifted
quotient product. The result is nonzero by the adapted-coordinate argument
following \eqref{addD}. Expand the combinations from Lemma~\ref{triple} only now,
in $\T(V)$. At least one term survives, using distinct original labels by
disjointness of the supports.
\end{proof}

\subsection{The deletion budget}\label{deletions}
Here the only feature of $w$ we need is that it works both in the whole
space and in every hyperplane with the induced filtration. The number of
axes of order $q$ in a subspace $L$ is $\dim\bigl(L/(L\cap F_{a-1})\bigr)\le K$,
by inclusion in $V/F_{a-1}$.

\begin{lem}\label{split}
Suppose $w\ge h$ bases suffice for a top selection in $V$ and in each
hyperplane. A list $E$ has a top selection if
\[
 m_E(X)\ \ge\
 \begin{cases}
 h & \codim X=1,\\
 w\codim X & \codim X\ge2.
 \end{cases}
\]
\end{lem}
\begin{proof}
If every hyperplane misses at least $w$ labels, the matroid union theorem
\cite{Ed} gives $w$ disjoint bases. Otherwise choose a hyperplane $H$ with
$m_E(H)<w$. For $X<H$,
\[
 m_{E\cap H}(X)=m_E(X)-m_E(H)
      \ge w\bigl(1+\codim_H X\bigr)-(w-1)>w\codim_H X .
\]
Thus $E\cap H$ contains $w$ disjoint bases of $H$. Take a top selection
there. The one-dimensional quotient $V/H$ has top degree at most $h$,
so that many labels outside $H$ suffice. In adapted coordinates the top
product in $H$ kills every extra factor from $H$, leaving just the
nonzero product of the quotient images.
\end{proof}

\begin{proof}[Proof of Theorem A]
Take $m=\max\{h+d,w+\ce{d/2}\}$ generating sets, reduce modulo $pG$
and select a basis from each before the deletions. After at most $d$ losses
the outside count in codimension $c$ is at least $mc-d$. This is at least
$h$ for $c=1$ and at least $wc$ for $c\ge2$. Proposition~\ref{mixedtransfer} and
Lemma~\ref{split} give a top selection, hence a certificate by Lemma~\ref{algebra}. By Proposition~\ref{transfer},
\[
       \frac{w}{h}=\frac{w_0}{h}+\frac{2\cdot3^K(b-1)}{q-1}
       \le\frac{w_0}{h}+\frac{2\cdot3^K}{p}\longrightarrow1 .
\]
For the lower bound repeat a coordinate generating set $h+d-1$ times
and delete $d$ copies of a generator of order $q$ on the first axis.
The remaining sums miss first coordinate $q-1$.
Since $w\le\ce{(1+\eps)h}$ for all sufficiently large $p$, this proves
\eqref{uniformbound}. Equality follows whenever $d\ge2(w-h)$,
which includes $d\ge\delta h$ for all sufficiently large $p$.
\end{proof}

\section{Binary products}\label{binary}

We first determine when the products of a prescribed length in a plane span a space large enough
to detect a given coefficient. We then use a Wronskian to control the common divisor of those
products. The degree estimate is related to the polynomial $abc$ method and its use for syzygy
gaps in two variables \cite{Mon,Tei}. We include the details because the unequal powers and the
inseparable case affect the counts.

\begin{lem}\label{divisor}
Let $L_i$ represent distinct directions in a plane, with multiplicities $m_i$ of sum $M$. For
$0\le d\le M$ put
\[
 n_i=\min(m_i,d),\qquad N=\sum_i n_i,\qquad
 C=\prod_i L_i^{m_i-n_i}.
\]
In the ordinary polynomial ring the products obtained by omitting $d$ labels span $C\Sym^{N-d}(k^2)$.
\end{lem}
\begin{proof}
Apply Lemma~\ref{productspan} with degree $M-d$. For a line spanned by
$L_i$ the ideal condition is divisibility by $L_i^{m_i-n_i}$.
The other subspaces impose no additional condition. The forms are
pairwise relatively prime and $\deg C=M-N$, giving the assertion.
\end{proof}

Let $1\le e\le h$ and $M=h+e+d$. If no subproduct of length $h+e$ has nonzero coefficient at
$z^hy^e$, then
\begin{equation}\label{div}
           C\in (z^q,y^{e+1}),\qquad D:=\deg C=h+e+d-N .
\end{equation}
Indeed, every surviving monomial of $C$ could be multiplied by a complementary monomial of
degree $N-d$ to detect its coefficient. The converse follows by divisibility. We always count
distinct directions without multiplicity.

\begin{lem}[Degree estimate]\label{wr}
Suppose \eqref{div} holds, $D\le h+e$, no linear factor of $C$ has multiplicity at least $q$,
and $y$ does not divide $C$. Let $r$ be the number of directions in $C$. Then $D\ge q$ and for
some power $t$ of $p$ with $1\le t\le b$,
\begin{equation}\label{unequal}
              q-(D-e-1)\le (r-1)t .
\end{equation}
When $e=h$ there is an integer $\ell\ge1$ such that
\begin{equation}\label{equal}
          D\ge q+t\ell,\qquad \ell\ge q/t+2-r .
\end{equation}
\end{lem}
\begin{proof}
Pass to an algebraic closure. Since $C(z,1)$ has degree $D$, \eqref{div} gives
\[
 C(z,1)=z^qU+V,\qquad \deg U=D-q,\qquad \deg V\le D-e-1<q .
\]
In particular $U\ne0$. If $V$ were a scalar multiple of $U$, including zero, a root would have
multiplicity at least $q$. Divide out the greatest common divisor $g$ and write $U=gA^t$,
$V=gB^t$ with $t$ the largest common Frobenius power. The coprime pair $A,B$ is nonproportional.
Since $\deg U,\deg V<q$ we have $t\le b$. Write $\ell=\deg A$ and $j=\deg B$.

The polynomial $J=z^{q/t}A+B$ has degree $q/t+\ell$ and at most $r$ distinct roots since
$gJ^t=C(z,1)$. As $p\mid q/t$,
\[
                   A'J-AJ'=A'B-AB'\ne0.
\]
For if the right side vanished, coprimality would give $A'=B'=0$, contrary to maximality of $t$.
At a root of $J$ of multiplicity $u$, the Wronskian has order at least $u-1$, also when $p\mid
u$. Consequently
\[
          q/t+\ell-r\le\deg(A'B-AB')\le\ell+j-1 .
\]
Since $tj\le D-e-1$, this gives \eqref{unequal}. At $e=h$ we have $j\le\ell$ and $\ell\ge1$. The
upper bound improves to $2\ell-2$, by cancellation of the leading terms if $j=\ell$. This proves
\eqref{equal}.
\end{proof}

\begin{lem}[Unequal powers]\label{unequalplane}
Let $1\le e\le h$. Suppose there are at least $h+e+b$ labelled forms $z+\alpha_i y$, with at
least $e$ forms of other slopes for each slope. Some $h+e$ of the forms have a product with
nonzero coefficient at $z^hy^e$.
\end{lem}
\begin{proof}
If $h$ slopes agree, take those $h$ forms and $e$ forms of different slope from the common one.
The shear taking the common direction to $z$ preserves $(z^q,y^{e+1})$ and acts trivially in top
degree. The coefficient in these coordinates is nonzero.

Otherwise retain any $h+e+b$ labels and use Lemma~\ref{divisor} with $d=b$. If the desired
coefficient always vanishes, Lemma~\ref{wr} applies. Since $N\ge rb$,
\[
          q-(D-e-1)=2+N-b\ge 2+(r-1)b ,
\]
contradicting \eqref{unequal}.
\end{proof}

\begin{prop}[Plane threshold]\label{plane}
Suppose $q>2$, and let a list of nonzero vectors in a plane have at least $h$ labels outside
each line. It has a top selection at length at least $2h+c_{\rm all}$. If it occupies at most
$m$ directions, $3\le m\le p+1$, length $2h+c_m$ suffices.
\end{prop}
\begin{proof}
If some direction occurs at least $h$ times, take $h$ of its copies and $h$ other labels.
Otherwise take the whole list, writing its length as $2h+d$ with $d$ at least the proposed
constant. Suppose there is no top selection. Apply Lemma~\ref{divisor} with this $d$. The ideal
$(z^q,y^q)$ is invariant under changes of basis. After extending scalars we may choose
coordinates so that $y$ does not divide $C$. By \eqref{div}, Lemma~\ref{wr} and $N\ge rd$,
\[
 q+t\le D,\qquad 2q-(r-2)t\le D\le 2q-2-(r-1)d .
\]
In particular $r\ge3$ and
\begin{equation}\label{critical}
              (r-1)d+2\le\min\{q-t,(r-2)t\}.
\end{equation}
For $r\le m$ the second bound gives
\[
       d\le b-\frac{b+2}{r-1}\le b-\frac{b+2}{m-1}<c_m .
\]
For unrestricted $r$, if $t<b$ then $d<t\le b/p\le c_{\rm all}$. For $t=b$ use the preceding
argument when $r\le p+1$. When $r>p+1$ the first bound in \eqref{critical} gives
$d\le((p-1)b-2)/p<c_{\rm all}$. All cases contradict the choice of $d$.
\end{proof}

\begin{prop}[A plane with two different weights]\label{different}
Let $q>Q$ be powers of $p$, $h=q-1$ and $e=Q-1\ge1$. In
$k[z,y]/(z^q,y^Q)$ consider a list of nonzero forms. Suppose that at least $h$ labels lie
outside $ky$, and at least $e$ outside each other line. A top selection exists at length $h+2e$
or greater. This length is best possible under the stated line conditions.
\end{prop}
\begin{proof}
If at least $e$ labels lie on $ky$, take $e$ of them and any $h$ outsiders. Otherwise reserve
all $j<e$ labels on $ky$ and write $u=e-j$. We need the coefficient at $z^hy^u$ in a product of
normalized forms $z+\alpha y$. If $h$ of their slopes agree, at least $u$ other slopes are
available, counted with multiplicities, and the shear in Lemma~\ref{unequalplane} proves the
claim.

Otherwise retain $h+2u$ normalized labels, possible since $h+2e-j\ge h+2u$. Apply
Lemma~\ref{divisor} with $d=u$. Failure would imply $C\in(z^q,y^{u+1})$, hence $D\ge q$ because
$y$ does not divide $C$. A single direction in $C$ cannot account for this degree since every
multiplicity is below $h$. But with at least two directions in $C$ we have $N\ge2u$, so
$D=h+2u-N\le h$, a contradiction.

For sharpness take $q-Q+e-1$ copies of $z$ and $Q+e-1$ copies of $z+y$. Their total is $h+2e-1$
and the line conditions hold. Every $h+e$ of them retain the factor
\[
             z^{q-Q}(z+y)^Q=z^q+z^{q-Q}y^Q ,
\]
which vanishes in the stated ring.
\end{proof}

\section{Passing from planes to arbitrary rank}\label{higher}

We return to the filtered spaces of Section~\ref{filtration}. The next lemma allows two labels
outside a hyperplane to supply a factor inside it. The cost is that both labels must be set
aside, even though each term of the expanded product uses only one of them.

\begin{lem}\label{exchange}
Let $K$ be a hyperplane of $H$ and $P\ne0$ a homogeneous element of $\T(K)$ of degree $D(K)-v$,
where $v\ge1$. Suppose a list $L$ in $H$ has nonzero product and satisfies
\begin{align}
 |L|-2v+1&>D(H)-2\eta(H),\label{ex1}\\
 m_L(K)&\ge2v,\label{ex2}\\
 m_L(W)&\ge v\quad\text{for every hyperplane }W\ne K\text{ of }H.\label{ex3}
\end{align}
Normalize the labels outside $K$ to have the same image modulo $K$. One can multiply $P$ to the
top of $\T(K)$ by $v$ factors, each an inside label or the difference of two outside labels,
using no label twice.
\end{lem}
\begin{proof}
Take a longest sequence of disjoint choices preserving nonvanishing, and suppose its length $j$
is less than $v$. Let $Q$ be the resulting product. An unused outside label $w$ exists by
\eqref{ex2}. The space $\Ann_K(Q)=\{u\in K:uQ=0\}$ is proper because $Q$ is below the top
degree. Each unused inside label, and each difference of unused outside labels, belongs to this
space. Thus all unused labels lie in the proper subspace
\[
                            kw+\Ann_K(Q).
\]
Even after omitting $w$, more than $D(H)-2\eta(H)$ unused labels remain by \eqref{ex1}. Their
product survives as a divisor of $P_L$. By \eqref{addD} any subspace of codimension at least two
has top degree at most $D(H)-2\eta(H)$. Thus the remaining labels span the hyperplane
$W=kw+\Ann_K(Q)$, even without $w$. In particular $W\ne K$.

At least $v>j$ original labels miss $W$, and all have been used. Some chosen pair $x,x'$
therefore has both ends outside $W$, since otherwise each of the $j$ choices would use at most
one label outside $W$. In the product replace $x-x'$ by one of $x-w$ and $w-x'$. At least one
replacement preserves nonvanishing since their sum is the original factor. Now the unused labels
span $H$, as they contain the previous unused labels other than $w$ and one of $x,x'$ outside
$W$. Whenever labels span $H$, their inside labels and the differences of their normalized
outside labels span $K$, by subtracting one fixed outside label from the others. Thus the
sequence can be extended, a contradiction.
\end{proof}

\begin{thm}[Filtered plane reduction]\label{filtered}
In a filtered space $V$ suppose that
\begin{align}
 m_E(W)&\ge D(V/W) &&\text{for every hyperplane }W,\label{fone}\\
 m_E(W)&\ge 2\bigl(D(V/W)-\eta(V/W)\bigr)
      &&\text{for every flat }W\text{ of codimension at least three}.\label{fmany}
\end{align}
Then $E$ has a top selection if and only if every plane quotient has one in its induced filtration.
\end{thm}

\begin{proof}
Necessity follows from Lemma~\ref{span}. For sufficiency use Lemma~\ref{levels}. All the counts
pass to the resulting quotient by preimages. A flat of the projected list lifts to the span of
the original flat and the labels in that projected flat. Thus all its plane quotients have top
selections as well. The cases of quotient dimension zero, one and two follow respectively from
the empty product, the hyperplane condition and the plane hypothesis.

Call the new space $V$ and let $s=\dim V\ge3$. For this proof only, $q$ denotes the
\emph{smallest} truncation order in this space, $h=\eta(V)=q-1$ and $b=q/p$. Every weight
greater than $h$ is at least $2h+1$.

We may now work entirely in the quotient. Partition the projected list into $R$ and $B$ with
both products nonzero, choosing $|R|$ maximum. Suppose $|R|=D(V)-\delta$ with $\delta\ge1$. Each
member of $B$ kills $P_R$ by maximality, so $B$ is contained in a hyperplane $H$. Write
$|B|=D(H)-d$ with $d\ge0$. By \eqref{fmany} at the zero flat,
\[
       2D(V)-2h\le |R|+|B|=2D(V)-D(V/H)-\delta-d .
\]
Since $\delta\ge1$, the gap between weights forces
\begin{equation}\label{def}
                 D(V/H)=h,\qquad \delta+d\le h .
\end{equation}
There are $h+u$ labels outside $H$, all in $R$, with $u\ge0$. If $d=0$, append any $h$ outsiders
to $B$. Henceforth $d>0$, so $h\ge2$.

\casehead{Moving inside labels}
Set $k_0=\min\{d,\fl{u/2}\}$. Move up to $d-k_0$ labels of $R\cap H$ into $B$, one at a time,
preserving nonvanishing, stopping only when the requested number has been moved or no further
move is possible. If $j$ labels have been moved, denote the new lists by $R',B'$ and put
\[
        e=d-j,\qquad \Delta=\delta+j,\qquad \Delta+e\le h .
\]
Thus $|B'|=D(H)-e$ and $|R'|=D(V)-\Delta$. They still partition the list.

If $e=k_0$, complete $P_{B'}$ in $H$ using $R'$ by Lemma~\ref{exchange}, with $H$ playing the
role of $K$ and $v=e$. For $e=0$ nothing is required. Otherwise there are at least $h+2e$
outsiders, each hyperplane contains at most $D(V)-h$ labels of $R'$ and so misses at least
$h-\Delta\ge e$, and
\[
             |R'|-2e+1\ge D(V)-h-e+1>D(V)-2h.
\]
At most $2e$ outsiders have been used. Append $h$ unused outsiders to the top product on $H$.
The resulting product survives. On expanding all differences, at least one term survives and
uses distinct labels, as required.

\casehead{When the moves stop early}
Now $e>k_0$ and $u\le2e-1$. The remaining list $R_0=R'\cap H$ kills $P_{B'}$ and spans a proper
subspace $K$ of $H$. In fact
\[
       |R_0|=D(H)-\Delta-u>D(H)-2h
\]
since $\Delta+u\le h+e-1<2h$. Its product is nonzero, so $D(H/K)\le\Delta+u<2h$. Thus $K$ is a
hyperplane of $H$, and $D(H/K)=h$. Both weights of $V/K$ are now $h$. This is the point at which
the uniform binary estimates of Section~\ref{binary} become applicable. Put
\[
       A=u-e,\qquad w=h-e,\qquad v=D(K)-|R_0|=\Delta+u-h .
\]
We have $0\le v\le A$ and $w\ge1$. Choose adapted complements $H=K\oplus ky$ and $V=H\oplus kz$
with $y,z$ of weight $h$. Since $K$ kills $P_{B'}$, homogeneity gives
\begin{equation}\label{Btop}
                     P_{B'}=\lambda\,\topm_K y^w,\qquad \lambda\ne0 .
\end{equation}
In the plane $V/K$ the outsiders of $H$ can be normalized to $z+\alpha y$. Each slope misses at
least $h-\Delta\ge e$ outsiders. Indeed the corresponding hyperplane in $V$ contains $R_0$ and
at most $D(V)-h$ labels of $R'$.

If $A\ge b$ there are at least $h+e+b$ outsiders. Lemma~\ref{unequalplane} gives $h+e$ of them
whose product completes \eqref{Btop}. Any term involving an additional variable of $K$ dies, and
the required exponents in the plane are $h,e$.

\casehead{Recovering the full plane quotient}
It remains that $0\le v\le A<b$. In particular $2v\le2b-2<h$. Write
\[
       |B'\cap K|=D(K)-L,\qquad |B'\sm K|=w+L ,
\]
where $L\ge0$. If $v=0$, the product on $R_0$ already reaches the top in $K$, regardless of $L$.
Otherwise, if $L\le h-v$, complete $P_{R_0}$ by $v$ labels of $B'\cap K$. Before each step more
than $D(K)-h$ of those labels remain, so they span $K$. In either case we have used only labels
of $K$. The entire plane quotient by $K$ is available, and $K$ is spanned by $R_0$. The plane
hypothesis finishes this case.

\casehead{When many labels leave $K$}
Suppose $v>0$ and $L>h-v$. Before using differences we can take
$j_0=\max\{0,h-L\}<v$ labels from $B'\cap K$ to extend $P_{R_0}$ in $K$, by the same spanning
argument. Let $B''$ be the unused part of $B'$ and $v'=v-j_0$. We verify Lemma~\ref{exchange}
for $B''$ in $H$.

First, since $2v<h$,
\[
 |B''|-2v'+1=D(K)+w+j_0-2v+1>D(H)-2h\ge D(H)-2\eta(H).
\]
Second, $L+2j_0\ge h$, so
\begin{equation}\label{reserve}
             m_{B''}(K)-2v'=w+L-2v+2j_0\ge w+h-2v .
\end{equation}
Finally, for every hyperplane $W\ne K$ of $H$, at least $h$ labels of $B'$ miss $W$. Indeed, use
an adapted complement $t$ of $W$ in $H$ and write $x\in K\sm W$ as $\alpha t+x_0$ with
$\alpha\ne0$ and $x_0\in W$. Since $xP_{B'}=0$, the highest exponent of $t$ in $P_{B'}$ must be
$D(H/W)$. Otherwise multiplication by $\alpha t$ gives a nonzero leading term that cannot
cancel. This exponent is at least $h$ and requires that many factors outside $W$. Thus at least
$h-j_0\ge v'$ such labels remain in $B''$.

The exchange lemma now completes the product on $K$. By \eqref{reserve} the unused projected
labels include at least $w+h-2v$ copies of the direction $y$, as well as all $h+u$ outsiders.
The total is at least
\[
                 2h+A+h-2v\ge 2h+h-A\ge 2h+b .
\]
Here $A\le b-1$ and $h\ge 2b-1$. The line $ky$ misses $h+u$ labels. Every other line misses at
least $e$ outsiders by the slope bound and at least $w$ copies of the direction $y$, giving
$e+w=h$. Proposition~\ref{plane} gives a top selection on these remaining plane labels. Multiply
by the completed product on $K$ and expand the differences. This proves sufficiency in the final
case.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{local}]
When all the weights are $h$, conditions \eqref{fone} and \eqref{fmany} follow from
\eqref{high}. Apply Theorem~\ref{filtered}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{counts}]
Every line of a plane quotient misses at least $h$ labels by \eqref{high}. Apply
Proposition~\ref{plane} in each quotient and then Theorem~\ref{local}. Sharpness is proved in
Section~\ref{sharp}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{single}]
Reduce $h$ generating sets to $V=G/pG$ with its filtration from Section~\ref{filtration}. They
give at least $sh$ labels outside each subspace of codimension $s$. This gives \eqref{fone}.
Each quotient $U$ has at most one weight $h$, and every other weight is at most $b-1$. For
$s=\dim U\ge3$,
\[
          2(D(U)-\eta(U))\le 2h+2(s-2)(b-1)\le sh,
\]
since $2(b-1)\le h$. This gives \eqref{fmany}.

Each plane quotient has at least $2h$ labels, with at least $h$ outside each line. If its
weights are $H_1>e$, apply Proposition~\ref{different}, since $H_1+2e\le h+2(b-1)\le2h$. If both
weights equal $e$, then $e\le b-1$ and $3e\le2h$, so Proposition~\ref{mixed} applies in that
plane. Theorem~\ref{filtered} and Lemma~\ref{algebra} now give the required certificate. As
observed in the introduction, $d$ additional sets allow $d$ deletions, and the coordinate
example proves necessity.
\end{proof}

\section{Sharp plane examples}\label{sharp}

The numerical improvement for few directions has a matching construction. It uses a product of
degree below the top which is forced to divide every candidate product.

\begin{prop}\label{examples}
Let $q>2$, $3\le m\le p+1$ and $g=m-2$. Suppose $X^g-1$ splits over $k$. There is a list on $m$
directions in $k^2$ of length $2h+c_m-1$, with no top selection. More precisely, every line has
at least $h$ labels outside it, and no direction occurs more than $h$ times.
\end{prop}
\begin{proof}
If $c_m=0$, then $b=1$ and $m=3$. Take $h-1$ copies of each coordinate and one copy of their
sum. The list is one label too short.

Otherwise put $d=c_m-1$. By \eqref{constants},
\[
                 d=\fl{\frac{gb-2}{g+1}},\qquad
                 0\le R:=gb-2-(g+1)d\le g .
\]
As $p\nmid g$, the following product has exactly $g+2$ distinct directions.
\[
             C_0=x^{q-gb}y^{q-gb}(x^g-y^g)^b
                 =x^qy^{q-gb}-x^{q-gb}y^q .
\]
Add $d$ copies of every direction and $R$ further copies of $x$. The resulting length is
$2q-gb+(g+2)d+R=2h+d$. After any $d$ deletions the product is still divisible by $C_0$, which
vanishes modulo $(x^q,y^q)$.

Before the additions every line misses at least $q$ labels, since $q-gb\ge b$. The greatest
final multiplicity is $q-gb+d+R=q-2-gd\le h$. This proves all assertions.
\end{proof}

With $g=p-1$ all directions belong to $\F_p$ and $C_0=(x^p y-xy^p)^b$. The unrestricted count is
therefore sharp over every field of characteristic $p$. With $g=1$ the three directions can be
realized by a triangle with parallel edges. With $g=2$ and odd $p$ the directions are
$x,y,x+y,x-y$. Section~\ref{graphs} gives their signed realization. For other $g$ the splitting
assumption concerns only the lower bound.

\begin{rem}\label{distinction}
The obstruction at $q=4$ illustrates the distinction between a coefficient and a sumset. Use two
copies of each of $(1,0),(0,1),(1,1)$ in $(\Z/4\Z)^2$. Their product vanishes by
Proposition~\ref{examples}. Yet they cover the group. For a target $(a_1,a_2)$ choose
$t\in\{0,1,2\}$ diagonal copies, avoiding the two possible residues $a_1+1$ and $a_2+1$ modulo
four. Each remaining coordinate lies in $\{0,1,2\}$.
\end{rem}

\section{An inverse result over the prime field}\label{inv}

When the plane is defined over $\F_p$, a single obstruction accounts for all failures
sufficiently close to the numerical threshold. The statement concerns the reductions of the
labels, so it applies to the group algebra of $(\Z/q\Z)^2$ even when $q>p$.

\begin{thm}\label{inverse}
Let $p$ be odd, $m_0=(p+3)/2$, and let a list of $2h+d$ nonzero vectors in $\F_p^2$ have at
least $h$ labels outside each line. Suppose $d\ge c_{m_0}$. There is no top selection if and
only if each of the $p+1$ directions has multiplicity at least $b+d$.
\end{thm}
\begin{proof}
If the stated multiplicities hold, any $2h$ labels contain $b$ copies of all directions. Their
product has the factor $(x^py-xy^p)^b$, up to a nonzero scalar.

Conversely, assume failure. All multiplicities $m_i$ are less than $h$ by the hyperplane
condition. Apply Lemma~\ref{divisor} without shortening the list. In homogeneous coordinates
write
\[
 C=x^q U+y^q V,\qquad \deg C=D<2q,\qquad
 D\le 2q-2-(r-1)d ,
\]
where $r$ is the number of distinct directions in $C$. The decomposition is unique because
$D<2q$ and exists by \eqref{div}. Neither form vanishes and they are not proportional, since $C$
has no factor of multiplicity $q$. Over $\F_p$ write $U=GA^t$, $V=GB^t$, taking the homogeneous
gcd $G$ and then the greatest possible power $t$ of $p$. This is possible over $\F_p$ by
perfection. Put
\[
       \ell=\deg A=\deg B\ge1,\qquad
       J=x^{q/t}A+y^{q/t}B,\qquad C=GJ^t.
\]
We have $t\le b$. The form $J$ splits over $\F_p$. Let $\rho\le r$ be its number of distinct
directions.

For clarity, the Wronskian count of Lemma~\ref{wr} applied to $J$ gives
\begin{equation}\label{rho}
             \ell\ge q/t+2-\rho,\qquad
             (\rho-1)d+2\le q-t\ell .
\end{equation}
For the first inequality one can move infinity off the roots of $J$ over the algebraic closure.
A change of variables replaces $A,B$ by an invertible linear combination of their transforms,
since $q/t$ is a power of $p$. It preserves coprimality and the property that the pair is not
simultaneously a $p$th power. Dehomogenizing, the leading member has degree $\ell$ and the
Wronskian has degree at most $2\ell-2$, as before. The second inequality follows from
$q+t\ell\le D$.

In particular $\rho\ge3$ and $d<t$. If $t<b$, then $t\le b/p\le\fl{b/2}\le c_{m_0}$, impossible.
Thus $t=b$. If $J$ has all $p+1$ directions, then $C$ has multiplicity at least $b$ on each of
them. By the definition of $C$ this gives $m_i\ge b+d$ for every $i$.

Suppose instead that $J$ misses a direction. We may put that direction at infinity by a change
over $\F_p$. Every root of $J(z,1)=z^p A(z,1)+B(z,1)$ belongs to $\F_p$, so it is a root of
$zA(z,1)+B(z,1)$. The latter has degree $\ell+1$ since $\deg A(z,1)=\ell$. Hence
\[
          p+2-\ell\le\rho\le\ell+1,\qquad \ell\ge(p+1)/2 .
\]
As $q+b\ell\le D\le2q-2$, we have $\ell<p$. From \eqref{rho} it follows that
\[
       d\le\frac{(p-\ell)b-2}{p+1-\ell}
        \le b-\frac{b+2}{m_0-1}<c_{m_0},
\]
a contradiction.
\end{proof}

\begin{cor}\label{missing}
Over $\F_p$ for odd $p$, assume \eqref{high} and that every plane quotient has at least
$2h+c_{m_0}$ labels. A top selection exists exactly when in each plane quotient of length $2h+d$
some direction occurs fewer than $b+d$ times. In particular, if every plane quotient omits at
least one direction, $2h+c_{m_0}$ is a sufficient plane count, sharp for this class.
\end{cor}
\begin{proof}
Combine Theorems~\ref{local} and~\ref{inverse}. For sharpness take $g=(p-1)/2$ in
Proposition~\ref{examples}, which is possible over $\F_p$.
\end{proof}

For $q=9$ the unrestricted threshold is $18$. At length $17$ we have $d=1=c_{m_0}$. Up to
projective equivalence and reordering, the only failure satisfying the line condition has
multiplicities $5,4,4,4$. This follows directly from Theorem~\ref{inverse} since the four
directions must each occur at least four times.

\section{How many generating sets are needed?}\label{loss}

Theorem~\ref{main} settles the case $d=h$ in all ranks. For $d>h$
start with $h+d$ sets. Discard $d-h$ of them, choosing sets hit by the
deletions first. At most $h$ losses remain among the $2h$ sets left, so $B_G(d)=C_G(d)=h+d$.
The plane theorem gives an exact formula in rank two and a wider range
of equality in each fixed rank.

\begin{thm}\label{curve}
Let $q=p^a$ with $a\ge2$ and $c=c_{\rm all}$. For $G=(\Z/q\Z)^2$ one has
\begin{equation}\label{curveeq}
          B_G(d)=\max\left\{h+d,\ h+\ce{\frac{c+d}{2}}\right\}.
\end{equation}
Suppose $n\ge3$ and exactly $k_0\ge2$ cyclic factors have order $q$. Put $r=\min\{n,k_0+1\}$. Then
\begin{equation}\label{curveineq}
 \max\left\{h+d,\ h+\ce{\frac{c+d}{2}}\right\}
 \le B_G(d)\le\max\left\{h+d,\ \ce{\frac{2h(r-1)+d}{r}}\right\}.
\end{equation}
In particular, when $(r-1)(h-d)\le h$, exactly $h+d$ sets suffice, both for a certificate and
for coverage.
\end{thm}
\begin{proof}
After at most $d$ deletions from $M$ generating sets, the reduced list has at least $Ms-d$
labels outside any codimension-$s$ subspace. In the equal-weight plane, $M\ge h+d$ and
$2M\ge2h+c+d$ suffice by Proposition~\ref{plane}. These give the upper bound in \eqref{curveeq}.

For $n\ge3$ take $M$ equal to the upper bound in \eqref{curveineq}. For $3\le s\le r$ we have
\[
                         Ms-d\ge 2h(s-1).
\]
Indeed, the requirement $M\ge 2h-(2h-d)/s$ is strongest at $r$ if $d\le2h$ and follows from
$M\ge h+d$ otherwise. For $s>r$ at most $k_0=r-1$ weights of the quotient $U$ are $h$, and hence
\[
 2(D(U)-\eta(U))\le 2h(r-1)+2(s-r)(b-1)\le Ms-d ,
\]
since $2(b-1)\le h$. This proves \eqref{fmany}. The hyperplane condition follows from $M-d\ge h$.

For the planes, $2M-d\ge2h+c$ follows from $M\ge h+d$ when $d\ge c$. If $d<c$, use $3M-d\ge4h$
to obtain
\[
                  2M-d\ge 2h+(2h-d)/3\ge2h+c
\]
because $c\le h/2$. This handles planes with two weights equal to $h$. For the remaining planes
the argument in the proof of Theorem~\ref{single} applies, since at least $2h$ labels remain and
each line misses at least $h$. Theorem~\ref{filtered} and Lemma~\ref{algebra} give the upper
bound. The stated range of equality is exactly when $2h(r-1)+d\le r(h+d)$.

In rank two the lower bound $h+d$ remains to be supplemented only when $M=h+\ce{(c+d)/2}-1\ge
h+d$. In that case
\[
                     2M-d\in\{2h+c-2,2h+c-1\}.
\]
Take the example of Proposition~\ref{examples} with $m=p+1$ over $\F_p$, trimming it to $2M-d$
labels. It still has no top selection. Add $d$ copies of one coordinate. The resulting list has
$2M$ labels and maximum multiplicity at most $h+d\le M$. It splits into $M$ bases. Indeed, order
equal directions consecutively and pair positions $i$ and $i+M$ for $1\le i\le M$. Lift these
pairs arbitrarily to $(\Z/q\Z)^2$. Each determinant is a unit. Deleting the added copies leaves
no certificate, by Lemma~\ref{algebra}.

For \eqref{curveineq} augment each of these generating pairs by a coordinate generating set of
the remaining direct summands. A certificate after the indicated deletions would give a top
selection on the first two coordinates by Lemma~\ref{span}. This proves the lower bound.
\end{proof}

For example, adjoining any number of cyclic summands of order below $q$ to $(\Z/q\Z)^2$ leaves
the answer equal to $h+d$ whenever $d\ge h/2$. For $(\Z/25\Z)^2$ the values of $B_G(d)$ at
$d=0,1,2,3,4$ are $26,27,27,28,28$. From $d=4$ on the answer is $24+d$. For rank two with
unequal cyclic orders Theorem~\ref{single} gives $h+d$ throughout. The second term of
\eqref{curveeq} is a bound for certificates. The example in Remark~\ref{distinction} explains
why the proof does not give this term for coverage.

\subsection{Two largest cyclic factors}
For primes at least five, smaller cyclic factors have no effect on
the certificate threshold when the largest order occurs twice.

\begin{thm}\label{two}
Let $p\ge5$, $q=p^a$ with $a\ge2$, and
$G=(\Z/q\Z)^2\oplus G'$ with $\exp(G')\mid q/p$. Put
$c=(p-1)p^{a-2}$. For every $d\ge0$,
\[
                B_G(d)=h+\max\left\{d,\ce{\frac{c+d}{2}}\right\}.
\]
In particular $C_G(d)=h+d$ for $d\ge c$.
\end{thm}
\begin{proof}
The lower bound is Theorem~\ref{curve}. Start with the stated number
$M$ of generating sets and delete at most $d$ labels. The reductions
satisfy the following counts in codimension $s$, since $M-d\ge h$ and
$2M-d\ge 2h+c$.
\begin{equation}\label{twooutside}
 m_E(X)\ge Ms-d\ge
 \begin{cases}
 h &s=1,\\
 sh+sc/2 &s\ge2.
 \end{cases}
\end{equation}
Apply Lemma~\ref{levels} and work in the resulting quotient, again denoted
by $V$, with projected list $E$. The counts pass to this quotient.
It suffices to select a top product there, and $E$ is the union of two
lists with nonzero products. In particular
\begin{equation}\label{twoupper}
                  |E\cap X|\le 2D(X)\qquad(X\le V).
\end{equation}
If at most one weight is $h$, the counts $m_E(X)\ge sh$ suffice by the
proof of Theorem~\ref{single}, which only uses these counts and the upper
bound $b-1$ on the other weights. If $V$ consists of two axes of weight $h$,
apply Proposition~\ref{plane}.

\casehead{At most two smaller weights}
Let $W=F_{a-1}$ in $V$, so $V/W$ has dimension two, and put
$j=\dim W\ge1$, $u=b-1$. All weights of $W$ are at most $u$ and $h>5u$.
Applying \eqref{twooutside} at zero and \eqref{twoupper} at $V$ gives
\[
              (j+2)(h+c/2)\le 4h+2ju.
\]
This is impossible for $j\ge3$. Indeed $c\ge4u/5$, so already at
$j=3$ we have $h+5c/2>6u$, and the difference increases with $j$.
Also
\begin{equation}\label{planereserve}
       m_E(W)\ge (j+2)(h+c/2)-2ju\ge 2h+c+3ju .
\end{equation}

\casehead{A hyperplane with few outside labels}
Suppose some hyperplane $H\supset W$ misses at most $h+3u$ labels.
We show that $E\cap H$ has a top selection in $H$. The hyperplane
$W$ of $H$ misses at least $h$ labels there by \eqref{planereserve}.
For any $X<H$ of codimension $i$ in $H$, \eqref{twooutside} gives
\[
            m_{E\cap H}(X)\ge ih+(i+1)c/2-3u .
\]
For $i=1$ this is at least $u$, enough for all other hyperplanes since
their one-dimensional quotients have weight at most $u$.
For $i=2$ it is at least $h+2u$. This suffices in every plane quotient
by Proposition~\ref{different} for unequal weights and
Proposition~\ref{mixed} for two equal weights at most $u$.
For $i=3$ it is at least $2h+2u$, which gives \eqref{fmany}.
Thus Theorem~\ref{filtered} applies in $H$. Append $h$ outside labels.

\casehead{Reserving the plane}
Henceforth every hyperplane containing $W$ misses at least $h+3u$
labels. We will form a top product in $W$ from linear combinations
on disjoint supports, using at most $3ju$ labels in total. We arrange
that after setting aside their supports every hyperplane containing $W$
still misses at least $h$ unused labels. Then \eqref{planereserve}
leaves at least $2h+c$ nonzero images in $V/W$.
Proposition~\ref{plane} completes the product, and expansion gives a
selection on distinct original labels.

Whenever the unused labels span a space containing $W$, their linear
combinations in $W$ supported on at most three labels span $W$.
Indeed choose at most two labels projecting to a basis of the image
modulo $W$ and eliminate these coordinates from each remaining label.
The resulting vectors span the kernel. Thus while the product in $W$
is below top degree, some such combination increases its degree
without killing it. In particular this works while fewer than $h$
labels have been used, since then the unused labels still span $V$
by \eqref{twooutside}. This finishes $j=1$.

\casehead{Two smaller weights and a restricted direction}
Let $j=2$ and let $v\le w\le u$ be the weights of $W$.
Suppose a hyperplane $H\supset W$ minimizing $m_E(H)$ among such
hyperplanes misses fewer than $h+6u$ labels. We form the first $v$
factors using at most two labels each, all inside $H$.
First take as many individual labels in $W$ as possible, up to $v$,
say $z$ labels. Products of at most $v$ nonzero vectors in $W$
survive because the defining relations have degree greater than $v$.
If $z<v$, these are all the labels of $E$ in $W$. Indeed the two
surviving products exclude zero labels. During these first $v$ steps
the unused labels of $E\cap H$ span a space of dimension at least two.
Otherwise some line of $V$ would miss at most $h+6u+2v$ labels,
contradicting \eqref{twooutside} in codimension three.
Their images modulo $W$ span at most a line, so a nonzero combination
in $W$ using at most two labels is available at every step.

Finish the remaining $w$ factors by the preceding elimination argument,
since $2v+3w\le5u<h$. At most $3u$ labels outside $H$ are used.
If $z=v$, the same holds for every hyperplane containing $W$.
If $z<v$, any other such hyperplane $H'$ satisfies
\[
 m_E(H')\ge \tfrac12 m_E(W)
       \ge 2h+c-z/2\ge h+3u+2(v-z).
\]
Here $H\cap H'=W$ and $H$ minimizes the outside count. The first $v$
steps use at most $2(v-z)$ labels outside $H'$, and the rest at most
$3u$. This preserves the required plane counts.

\casehead{Two smaller weights and ample room in the plane}
It remains that every hyperplane containing $W$ misses at least $h+6u$
labels. Any construction using at most $6u$ labels now respects the
plane counts. If every hyperplane misses at least $6u$ labels, the
elimination argument works throughout. Otherwise take a hyperplane
$H$ missing fewer than $6u$ labels. It does not contain $W$.
Put $L=H\cap W$, a line, and let $e=D(L)$ and $f=D(W/L)$.

First realize $e$ copies of a generator of $L$ by disjoint combinations
of at most three labels each inside $H$. Indeed every hyperplane of $H$
misses at least $2h+c-6u>3u$ labels of $E\cap H$, so the unused labels
there continue to span $H$ during these steps. For each of the remaining
$f$ factors take a fresh label outside $H$ and cancel its image in $V/W$
with at most two fresh labels of $H$. This is possible because $H$ maps
onto $V/W$ and any preimage in $H$ of a line there has codimension three
in $V$. It misses at least $3h+3c/2-6u>5u$ labels in $E\cap H$, whereas
we use at most $3e+2f\le5u$ inside $H$. At least $h$ outside labels were
available. Each resulting factor lies in $W\sm L$, so together with
the top product in $L$ they give a top product in $W$. This completes
the construction and the proof.
\end{proof}

For example, the values $26,27,27,28,28$ above for the plane of exponent
$25$ hold unchanged in $(\Z/25\Z)^2\oplus(\Z/5\Z)^j$ for every $j$.

The same argument proves a list criterion. Only the outside counts
on the right of \eqref{twooutside} were used, so any list with these
counts in the given filtered space has a top selection. This will allow
us to delete several copies of a label together.

\section{Coefficient sets modulo prime powers}\label{lists}

A single coefficient can replace several copies of a group element. For proper prime powers the
number of available residues alone does not measure the effect of this replacement. For example,
arbitrarily many coefficients in the same residue class modulo $p$ cannot change a sum in
$G/pG$.

Call $A\subseteq\Z/q\Z$ \emph{balanced modulo powers of $p$} if, for each $1\le j\le a$, the
numbers of its elements in the residue classes modulo $p^j$ differ by at most one. In
particular, a pair is balanced exactly when its difference is a unit. Any interval of length at
most $q$ with unit step is balanced. The following determinant calculation is related to
$P$-orderings \cite{Bha} and to the characterization of universal sampling sets at prime-power
lengths \cite{OSW}.

\begin{lem}\label{pascal}
For $0\le t<q$ the vectors
\[
                  \left(\binom{u}{0},\ldots,\binom{u}{t}\right),
                           \qquad u\in A ,
\]
span $\F_p^{t+1}$ if and only if $A$ contains a balanced subset of size $t+1$. Here binomial
coefficients are reduced modulo $p$.
\end{lem}
\begin{proof}
Represent residues by integers in $[0,q-1]$. The coefficients through degree $q-1$ of $(1+z)^u$
modulo $p$ depend only on $u\bmod q$ by Frobenius. For $t+1$ distinct representatives
$u_0,\ldots,u_t$ the determinant over the integers is
\[
               \det\left(\binom{u_i}{j}\right)_{0\le i,j\le t}
                      =\prod_{0\le i<j\le t}\frac{u_j-u_i}{j-i}.
\]
This is the Vandermonde formula in the binomial basis. The $p$-adic valuation of the numerator is
$\sum_{\ell\ge1}\sum_r\binom{n_{\ell,r}}2$, where $n_{\ell,r}$ counts the representatives of
residue $r$ modulo $p^\ell$. At each level a transfer from a class of size $u$ to one of size
$v\le u-2$ decreases the sum by $u-v-1$. Thus the minimum is attained precisely when the counts
differ by at most one. The consecutive integers $0,\ldots,t$ in the denominator attain all the
minima simultaneously. Thus this determinant is a unit precisely for a balanced subset, proving
the assertion.
\end{proof}

\subsection{A count from the digits of one monomial}
For $v_i\in G$ let $\bar v_i$ denote its image in $G/pG$.
Use coordinates $x_j$ from the cyclic decomposition of $G$.

\begin{prop}\label{digits}
Suppose $A_i\subseteq\Z/q\Z$ contains a balanced subset of size
$t_i+1$, where $0\le t_i<q$. Form the list with $t_i$ copies of each
$\bar v_i$. Suppose a subproduct is nonzero in $\T(G/pG)$, with
lexicographically largest surviving monomial $x^\gamma$. Write
$\gamma_j=\sum_{\nu=0}^{a_j-1}\gamma_{j\nu}p^\nu$ in base $p$. Then
\begin{equation}\label{digitbound}
             \left|\sum_i A_i v_i\right|
                \ge \prod_{j=1}^n\prod_{\nu=0}^{a_j-1}(1+\gamma_{j\nu}).
\end{equation}
The coefficients of labels unused by the chosen subproduct may be fixed
arbitrarily.
\end{prop}
\begin{proof}
Translate away the unused labels. In the subproduct $P$ replace $x_j$
by $x_j+z_j$ with both variables truncated at $q_j$. For any multi-index
$\beta$ whose digits satisfy $\beta_{j\nu}\le\gamma_{j\nu}$ the coefficient
of $z^\beta$ has leading monomial $x^{\gamma-\beta}$. Indeed its scalar
factor from the leading term is nonzero by the identity
\[
 (1+u)^{\gamma_j}=\prod_\nu(1+u^{p^\nu})^{\gamma_{j\nu}},
\]
and subtracting the same $\beta$ preserves lexicographic order on the
contributing monomials. These coefficients have distinct leading monomials.
By expanding the linear factors of $P$ we see that each coefficient is a
linear combination of subproducts of a single degree.

Identify $\F_p[G]$ with the truncated algebra as in Lemma~\ref{algebra}.
For $0\le r_i\le t_i$, Lemma~\ref{pascal} gives scalars with
\[
           \sum_{u\in A_i}\lambda_{i,u}(1+z)^u
                       \equiv z^{r_i}\pmod {z^{t_i+1}}.
\]
Substitute $z=X^{v_i}-1$ and multiply over all remaining labels, including
those with $r_i=0$. There is no component of degree below $\sum r_i$ and
the component of that degree is $\prod_i\bar v_i^{r_i}$. Thus the nonzero
coefficients obtained from $P$ lift to elements in the span of the group
elements indexed by allowed sums, with those coefficients as their lowest
homogeneous parts. The lifts are independent by taking the least degree in
a putative relation. Counting the choices of $\beta$ proves \eqref{digitbound}.
\end{proof}

\begin{cor}\label{digitdegrees}
In the situation of Proposition~\ref{digits}, let $D=|\gamma|$.
If $G=(\Z/q\Z)^n$, then for each $1\le j\le a$,
\[
       \log_p\left|\sum_i A_i v_i\right|
       \ \ge\ (a-j)n+\frac{D-n(q-p^j)}{(p-1)p^{j-1}} .
\]
For $q=p$ and $D=lh+u$ with $0\le u<h$ one has the sharper estimate
\begin{equation}\label{listcount}
                  \left|\sum_i A_i v_i\right|
                      \ge p^l(u+1)\ge p^{D/h}.
\end{equation}
\end{cor}
\begin{proof}
For $0\le z\le p-1$, concavity gives $\log_p(1+z)\ge z/(p-1)$.
Write $S$ for the sum of the digits in \eqref{digitbound}. Subtracting
$p^{j-1}S$ from $D$ and bounding each digit above position $j-1$ by
$p-1$ gives
\[
     D-p^{j-1}S\le n(p-1)\sum_{\nu=j}^{a-1}(p^\nu-p^{j-1})
               =n(q-p^j)-(a-j)n(p-1)p^{j-1}.
\]
This proves the first assertion. When $q=p$, transferring one unit
from a positive exponent to an exponent at least as large and below $h$
decreases the product in \eqref{digitbound}. Concentrating the exponents
gives $p^l(u+1)$, as claimed.
\end{proof}

\subsection{Coverage with coefficient sets}

\begin{thm}\label{coefficient}
Let $v_i\in G$ and give label $i$ a capacity $0\le t_i<q$. Suppose the list with
$t_i$ copies of $v_i$ contains a certificate. There are integers $0\le s_i\le t_i$ with $\sum_i
s_i=N_G$, chosen before the coefficient sets, with the following property. Whenever each
$A_i\subseteq\Z/q\Z$ contains a balanced subset of size $t_i+1$, one has
\[
                         \sum_i A_i v_i=G .
\]
On every label with $s_i=0$ one may fix the coefficient arbitrarily in $A_i$ before specifying
the target. The assertion persists under \eqref{robust}.
\end{thm}

\begin{proof}
Take $s_i$ to be the multiplicity of label $i$ in a certificate on the
repeated list. Each exponent of its top monomial is $q_j-1$, with every
digit equal to $p-1$. Thus the right side of \eqref{digitbound} is $|G|$.
The same multiplicities work after \eqref{robust} by Lemma~\ref{algebra}.
\end{proof}

\begin{cor}\label{smallalpha}
Let $q>p$ and put $R=(q-1)/(p-1)$. From any $2R$ generating sets of $G$ delete at most $R$
labels. Every target can still be represented using coefficients from any prescribed sets of
representatives modulo $p$ in $\Z/q\Z$, one set per remaining label. The numbers $2R$ and $R$
are best possible for each other.
\end{cor}
\begin{proof}
Take $p-1$ copies of each generating set and delete all copies of the lost labels.
Theorem~\ref{main} and Theorem~\ref{coefficient} apply, since every set of representatives is
balanced. For sharpness use the lists $\{0,\ldots,p-1\}$ on repeated coordinate bases. If only
$R-1$ first-coordinate labels survive, their ordinary sums are at most $(R-1)(p-1)<q-1$.
\end{proof}

For $q=p^2$ the corollary uses $2p+2$ generating sets with $p+1$ deletions. For the interval
$\{0,\ldots,p-1\}$, the corresponding numbers in \cite[Corollary~14]{Z} are $2p+3$ and $p+1$.

\subsection{An exact count with bounded multiplicities}
The preceding corollary uses $p-1$ copies of each surviving label. With
two largest cyclic factors we can determine the exact certificate threshold
for any multiplicity dividing $p-1$ in the following cases. The deletions here remove whole labels together with all their copies.

\begin{thm}\label{repeat}
Let $q=p^a$ with $a\ge2$ and $G=(\Z/q\Z)^2\oplus G'$.
Assume $G'=0$, or $p\ge5$ and $\exp(G')\mid q/p$.
Let $t\mid p-1$ with $t\ge1$. Put $R_t=h/t$ and
$C_t=c_{\rm all}/t$. After any $d$ deletions from $M$ generating sets, replace each surviving
label by $t$ copies. The least $M$ guaranteeing a certificate in the resulting list is
\begin{equation}\label{repeateq}
              R_t+\max\left\{d,\ce{\frac{C_t+d}{2}}\right\}.
\end{equation}
At this number of sets the original surviving labels represent every target with any coefficient
sets containing balanced subsets of size $t+1$.
\end{thm}
\begin{proof}
Both $R_t$ and $C_t$ are integers by \eqref{constants}. For $M$ as in \eqref{repeateq}, the
repeated reductions have at least $t(Ms-d)$ labels outside any subspace
of codimension $s$. Since $t(M-d)\ge h$ and $t(2M-d)\ge2h+c_{\rm all}$,
these counts imply \eqref{twooutside}. Apply Proposition~\ref{plane}
when $G'=0$ and the list criterion following Theorem~\ref{two} otherwise.
Lemma~\ref{algebra} and Theorem~\ref{coefficient} give both conclusions.

For the lower bound it suffices to treat the plane. Adjoin a coordinate
generating set of $G'$ to each generating pair. A certificate after
repetition would project to a top selection in the plane by Lemma~\ref{span}.

The coordinate example forces $M\ge R_t+d$. Suppose that $M$ is one less than \eqref{repeateq}
and still satisfies this inequality. Set $u=2M-d-2R_t$, so $0\le u\le C_t-1$. Distribute
$2R_t+u$ labels as evenly as possible among the $p+1$ directions of $\F_p^2$. Each direction
gets at least $\ce{b/t}+u$ labels. Indeed, writing $c=c_{\rm all}$, we have
\begin{align*}
 t\bigl(2R_t-(p+1)\ce{b/t}-pu\bigr)
 &\ge 2h-(p+1)(b+t-1)-p(c-t)\\
 &=p-1-t\ge0 ,
\end{align*}
where $pc=(p-1)b$. No direction receives more than $R_t$ labels since $u\le R_t$.

Add $d$ labels in a single direction. The $2M$ labels can be paired into bases as in
Theorem~\ref{curve}, since all multiplicities are at most $R_t+d\le M$. Lift the bases and
delete the added labels. After repetition one must omit exactly $tu$ copies to obtain a
selection of size $2h$. Each direction then retains at least $b$ copies, forcing the vanishing
factor $(x^py-xy^p)^b$. Thus no certificate exists.
\end{proof}

For $q=p^2$ and $t=p-1$ this gives $p+2$ sets at $d=0$, matching the algebraic lower bound in
\cite[Corollary~14]{Z} in rank two. For every $d\ge1$ the answer in that case is $p+1+d$, also
sharp for coverage with arbitrary sets of representatives modulo $p$ by the coordinate example.
For example, in $(\Z/25\Z)^2\oplus(\Z/5\Z)^j$ for any $j\ge0$,
seven generating sets suffice even after one deletion when each coefficient
set contains representatives of all five residues modulo five.

\section{Surviving degrees and the number of sums}\label{support}
Let $d_q(E)$ be the maximum number of labels of a list $E$ over $k$
whose product is nonzero in $\T_q(V)$. We give two estimates in terms of
the matroid union ranks \eqref{unionnumber}. The first is sensitive to a
remainder modulo $2h$. The second takes advantage of a density bound
strictly below $2h$.

\subsection{The estimate in blocks of $2h$}
For $q=p$ the annihilator theorem of Keevash \cite[Theorem~1.2 and
Section~6]{K} yields $2d_p(E)\ge\rho_{2h}(E)$, via the square-zero
algebra. See also \cite[Proposition~5.21]{JM} for a rank-dependent
refinement. The prime case of the next estimate appeared in
\cite[Proposition~6.1 of v1]{Strong}. We extend it to all prime powers
using the subspace criterion of Proposition~\ref{mixed}, related to
\cite[Theorem~4 and Corollary~5]{Z}.

\begin{prop}\label{block}
Write $\rho_{2h}(E)=2hj+u$ with $0\le u<2h$. Then
\[
                      d_q(E)\ge hj+\min\{u,h\}.
\]
\end{prop}
\begin{proof}
Take a sublist $S$ of size $M=\rho_{2h}(E)$ and density at most $2h$.
Assume $M>0$ and let $l=\ce{M/(2h)}$. Over an infinite extension of $k$
project the span of $S$ to dimension $l$ so as to preserve every independent
sublist of size at most $l$. This is possible since each such sublist
requires a nonzero minor, and a finite product of nonzero polynomials
is nonzero. For any proper subspace of dimension $i$ in the image the
original labels projecting into it have rank at most $i$. Hence it contains
at most $2hi$ projected labels.

Adjoin $v=\max\{0,(2l-1)h-M\}$ vectors in general position one at a time,
avoiding all proper subspaces spanned by the current list. The bound
$2hi$ on proper subspaces persists. Indeed a proper $i$-space containing
the new vector contained old labels of rank at most $i-1$. In codimension
$c\ge1$ the outside count is now at least
$(2l-1)h-2h(l-c)=(2c-1)h$. Proposition~\ref{mixed} gives a top selection
of size $hl$. Discarding the auxiliary vectors leaves a nonzero product
of at least $hl-v=hj+\min\{u,h\}$ original factors. The product was
nonzero before projection and before scalar extension, since both operations
preserve zero.
\end{proof}

\subsection{The density estimate}
\begin{thm}\label{quadratic}
Suppose $q>2$ and $1\le s\le2h$. Let $\alpha_s$ be the positive root in \eqref{root} with $h=q-1$.
For every list $E$ over $k$ we have
\[
                 d_q(E)\ge\ce{\alpha_s\rho_s(E)} .
\]
\end{thm}

At $s=2h$ the root is $1/2$, and for $s<2h$ it is strictly larger.

\begin{proof}[Proof of Theorem~\ref{quadratic}]
Pass to a maximum sublist of density at most $s$, still denoted $E$, and work
in its span. Put $N=|E|$ and $\alpha=\alpha_s$. We induct on the rank $n$,
the case $n=0$ being immediate. For any $w$-space $W$,
\begin{equation}\label{unionquot}
                         \rho_s(E/W)\ge N-sw .
\end{equation}
Indeed the inverse image of a $j$-space contains at most $s(j+w)$ labels,
so \eqref{unionnumber} applies. Zero projections can be discarded.

Take $W$ from Lemma~\ref{levels}. If $w=\dim W>0$, induction and the extension
part of the lemma give
\[
                   d_q(E)\ge hw+\alpha(N-sw)\ge\alpha N .
\]
Here $s\alpha\le h$, by substituting $h/s$ in the quadratic and using $s\le2h$.
Likewise $\alpha\le1$ by substituting $1$.

If $W=0$, there are no zero labels by the density bound. Among partitions
$E=R\sqcup L$ with both products nonzero, maximize $a=|R|$. We are done if
$L$ is empty. Otherwise let $H=\Span L$ and $r=\dim H>0$. Every member of
$L$ kills $P_R$, since it could otherwise move to $R$. Use coordinates for
$H$ followed by $n-r$ actual members of $R$ projecting to a basis modulo $H$.
Every surviving monomial of $P_R$ contains the top monomial of $H$ and
each of these last $n-r$ variables. Thus
\[
            a\ge hr+n-r,\qquad r\le\frac{a-N/s}{h-1},
\]
where $N\le sn$. Applying induction to $E/H$ and using \eqref{unionquot}
gives $C\subseteq R$ of size at least $\alpha(N-sr)$ surviving modulo $H$.
Then $P_LP_C\ne0$ by the observation after \eqref{addD}, and
$P_{R\sm C}\ne0$ by divisibility. Comparing $L\cup C$ with $R$ gives
\[
        a\ge N-a+\alpha(N-sr),\qquad
        \bigl(2(h-1)+s\alpha\bigr)a\ge(h-1+h\alpha)N .
\]
The defining quadratic gives $h-1+h\alpha=\alpha(2(h-1)+s\alpha)$.
\end{proof}

We give two consequences, first for prescribed deletions and then for sums.
For the rest of this section $q=p$ and $h=p-1$.

\begin{cor}\label{prescribed}
For odd $p$, let $I$ be a prescribed basis in a union $M$ of $p$ bases.
Then
\[
 d_p(M\sm I)\ge
 \max\bigl\{h\ce{n/2},\,\ce{\alpha_p hn}\bigr\}.
\]
If $I$ is an input basis, $\alpha_p$ may be replaced by $\alpha_h$.
\end{cor}
\begin{proof}
The remaining $hn$ labels have density at most $p$, or at most $h$ in
the second case. Apply Theorem~\ref{quadratic} and Proposition~\ref{block}.
\end{proof}

For even $n$ both quadratic estimates strictly improve $h\ce{n/2}$. Table~\ref{deletetable} compares the bounds.
\begin{table}[ht]
\caption{Guaranteed surviving degree for $n=10$. The middle columns distinguish
an arbitrary deleted basis from one of the input bases. The last column is $n(p-1)$.}
\label{deletetable}
\centering
\begin{tabular}{@{}rrrrr@{}}
\toprule
$p$&Proposition~\ref{block}&Any basis&Input basis&Full length\\
\midrule
3&10&12&15&20\\
5&20&24&27&40\\
7&30&37&39&60\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem C]
Keep $\ell$ coefficients per label. Any set of residues modulo $p$
is balanced. The list with $\ell-1$ copies per label is a union of
$s=m(\ell-1)$ bases, so $\rho_s=sn$. By Theorem~\ref{quadratic}
it has a surviving product of degree at least $\alpha_s sn$.
Now \eqref{listcount} gives the assertion. Take $\ell=2$ and the
pairs $\{0,1\}$ for subset sums.
\end{proof}

The argument before specializing to $q=p$ also gives a bound for
$(\Z/q\Z)^n$ with $q>p$. For $s$ generating sets, $1\le s\le2h$,
take one basis of reductions from each. If $q>2$, we may substitute
$D=\ce{\alpha_s sn}$ in Corollary~\ref{digitdegrees}, with the root
computed at $h=q-1$. For instance, when $q=p^2$ the resulting exponent
of $p$ is at least
\[
         \max\left\{\frac{D}{p(p-1)},\ n+\frac{D-n(p^2-p)}{p-1}\right\}.
\]

\begin{ex}\label{coverage}
Even coverage for every assignment of pairs on a fixed list does not imply
that its product survives. In $\F_5^2$ take
\[
             x,x,y,y,\quad x+y,\ 2x+y,\ 3x+y,\ 4x+y .
\]
Its product is $x^2y^2(y^4-x^4)=0$ in $\T_p(\F_5^2)$. To prove coverage, translate
each pair to its centre. It becomes $\{\pm1\}$ or $\{\pm2\}$. The first
four labels give a Cartesian product of two sets of size at least three.
It suffices that the sums from the last four labels meet every product of
two three-element sets.

Write the four half-differences as $t_1,\ldots,t_4\in\{1,2\}$, in order of
the slope parameter $a$ in $ax+y$. Multiplying both coordinates by two
interchanges the two half-differences up to sign. Rescaling the first
coordinate permutes the parameters by multiplication in $\F_5^*$. Hence
there are four cases. With two entries of each kind, the two positions of
the twos are either opposite or have ratio $2$ or $3$.
For a fixed first coordinate $r$ the possible second coordinates form
\[
 D_r=\left\{\sum_{a=1}^4\epsilon_a t_a:
       \sum_{a=1}^4 a\epsilon_a t_a=r,\quad\epsilon_a\in\{1,-1\}\right\}.
\]
To compute these sets by hand, group the opposite parameters $a,-a$.
Writing $c=t_a$, $d=t_{5-a}$, their contributions are
$\pm(a(c-d),c+d)$ and $\pm(a(c+d),c-d)$. Adding the two groups gives
the table below, where a string denotes a set of residues and $D_{-r}=-D_r$.
\[
\begin{array}{c|ccc}
(t_a)&D_0&D_1&D_2\\ \hline
1111&014&023&023\\
1112&23&014&234\\
1221&01234&0&1234\\
1122&1234&02&01
\end{array}
\]
In each row the union of any three of the five sets $D_r$ has size at least
three. In the last row the four sets at nonzero $r$ contain zero and a
different nonzero residue each. Thus the union meets every three-element
set, proving coverage.
\end{ex}

\section{Progressions and totally unimodular matrices}\label{progressions}
For a totally unimodular matrix and progressions of a common invertible
difference we can work with any modulus. The argument has two steps.
A covering statement provides a real solution. Integrality then allows
us to discard a single auxiliary column.

The following form of zonotope covering is related by duality to the
real box covering in \cite[Theorem 2.3]{Jint} and to the argument of
Alon, Buci\'c and Davies \cite{ABD}. We use the formulation in
\cite[Theorem 7.1]{ClaudeN}, with a regularized minimization to cover
boundary points of the base polytope.

\begin{lem}\label{cover}
Let $a_i\in\Z^n$ span $\mathbb R^n$, and let $w$ be a convex combination of
indicator vectors of column bases. Every vector modulo $\Z^n$ is represented
by $\sum_i g_i a_i$ with $g_i$ in any prescribed closed intervals of lengths $w_i$.
\end{lem}
\begin{proof}
It suffices by translation to use intervals centred at zero.
For a real vector $x$ indexed by the columns put
\[
 L(x)=\sum_i e^{x_i}a_i a_i^t,\qquad
 \Phi(x)=\log\det L(x)-w\cdot x .
\]
Cauchy--Binet expresses the determinant as a sum over bases $I$ of
$\det(a_i:i\in I)^2\exp(\sum_{i\in I}x_i)$. Every squared determinant is at
least one, and at least one exponent sum is at least $w\cdot x$.
Thus $\Phi\ge0$. Minimize $\Phi(x)+\epsilon\|x\|^2$ for $\epsilon>0$.
A minimizer exists by coercivity and satisfies $\epsilon\|x\|^2\le\Phi(0)$.
At these minimizers, as $\epsilon\to0$,
\[
             e^{x_i}a_i^tL(x)^{-1}a_i=w_i-2\epsilon x_i\longrightarrow w_i .
\]
Choose a representative $z$ of the target minimizing $z^tL^{-1}z$ in its
lattice coset. Comparison with $z\pm a_i$ gives
$|a_i^tL^{-1}z|\le a_i^tL^{-1}a_i/2$.
Now $z=\sum_i g_i a_i$ for $g_i=e^{x_i}a_i^tL^{-1}z$.
These coefficients are bounded, and any limit along a convergent subsequence
represents the target with $|g_i|\le w_i/2$.
\end{proof}

\begin{prop}\label{progressionprop}
Let $A$ be an integer, full-row-rank, totally unimodular matrix of rank $n\ge1$ and take modulus
$m\ge2$. Give column $a_i$ an arithmetic progression of length $c_i+1$ ($c_i\ge0$) in $\Z/m\Z$, with a
common difference that is a unit of $\Z/m\Z$. Repetitions in a progression are allowed. Suppose
\[
 \sum_{i:\,a_i\notin X}c_i\ge m\,\operatorname{codim} X-1
\]
for every proper real subspace $X$. Then for every $b\in(\Z/m\Z)^n$ there are choices $t_i$ in the
given progressions with $\sum_i t_i a_i=b$.
\end{prop}

\begin{proof}
Subtract the initial terms and rescale by the common step. Replace each column by $c_i$ copies
carrying $0,1$. The condition and matroid union give at least $mn-1$ labels partitionable into $m$
independent lists. Use exactly this many. They form $m-1$ bases and an independent list of size
$n-1$. Add a copy of an original column completing that list to a basis. Total unimodularity
persists.

The uniform average of the $m$ bases gives marginal $1/m$ on the chosen copies. Apply
Lemma~\ref{cover} to the target divided by $m$, using intervals $[0,1/m]$ on ordinary
copies and $[-1/(2m),1/(2m)]$ on the new one.
After scaling we have an integer lift $b$ of the target and a solution
\[
 A' y+a t=b,\qquad 0\le y\le1,\qquad |t|\le1/2 ,
\]
where $A'$ denotes the ordinary copies. Enlarge the last interval to $[-1,1]$. The resulting
bounded polytope is integral by total unimodularity, so its projection onto $t$ has integer
endpoints. Since that interval meets $[-1/2,1/2]$, it contains $0$. Fix $t=0$ and apply
integrality again. Set the unused ordinary copies to zero. The resulting Boolean vector, grouped
by the original columns, gives the required solution.
\end{proof}

\begin{cor}[Arbitrary ternary lists]\label{ternaryTU}
Let $A$ be a full-row-rank totally unimodular matrix of rank $n$.
For each column choose a nonempty set $A_i\subseteq\Z/3\Z$.
If $\sum_{i:\,a_i\notin X}(|A_i|-1)\ge3\operatorname{codim}X-1$
for every proper real subspace $X$, then the allowed sums fill $(\Z/3\Z)^n$.
\end{cor}
\begin{proof}
Every nonempty subset of $\Z/3\Z$ is a progression of difference one.
\end{proof}

For a connected graph use a reduced incidence matrix. The hypothesis of
Proposition~\ref{progressionprop} follows if every partition into $r\ge2$
nonempty parts has crossing capacity at least $m(r-1)-1$. Indeed take the
components of the spanning subgraph of columns in $X$. With $r$ components
its rank is $|V(G)|-r$, so $r-1\ge\operatorname{codim} X$, and every crossing
column lies outside $X$. In particular one can prescribe the sum-zero
boundary. For the orientation problem with disjoint spanning trees
see \cite{MNW}. The allowance of one is sharp already for a single row
with $m-2$ columns equal to $1$ and lists $\{0,1\}$, for $m\ge3$.
For $m=2$ take a single column equal to $1$ and a singleton list.

\section{Prescribed boundaries of signed graphs}\label{graphs}

A signed graph may have loops and parallel edges. Choose a reference bidirection. Its incidence
matrix $M$ has, up to column signs, the columns $e_u-e_v$ for positive links, $e_u+e_v$ for
negative links, $2e_u$ for negative loops, and zero for positive loops. We call the vectors in
$M(\Z/q\Z)^E$ the compatible boundaries modulo $q$. For an edge set $A$ write $r(A)$ for its
real column rank, and put $r=r(E)$. A \emph{frame basis} is a basis of this column matroid
\cite{Zas}.

Jaeger, Linial, Payan and Tarsi \cite{JLPT} connected additive bases with group connectivity.
Choosing between $1$ and $-1$ on every edge amounts to choosing a bidirection. For ordinary
graphs this gives the modular orientation problem studied in \cite{MNW}. For signed graphs,
\cite[Theorem~1.2]{Signed} gives the stronger ternary rank count $3s-1$, and
\cite[Section~8.5]{Signed} treats prime-field pairs using connectivity and frustration. The
forest result of \cite[Theorem~8.1]{Circular} also concerns prime-field pairs. Our application
below is stated for \emph{proper odd prime powers}. Each pair may have its own unit difference,
and only a fixed set of edges remains available to correct the boundary.

\begin{thm}\label{signedtheorem}
Let $q=p^a$ with $p$ odd and $a\ge2$. For every $A\subseteq E$ of rank loss $s=r-r(A)>0$ suppose
\begin{equation}\label{signedcount}
          |E\sm A|\ \ge\
          \begin{cases}
             h &s=1,\\
             2h+c_4 &s=2,\\
             2h(s-1)&s\ge3,
          \end{cases}
          \qquad c_4=\fl{\frac{2b+1}{3}}.
\end{equation}
One can choose a set $J$ partitionable into $h$ frame bases so that the following holds.
Prescribe arbitrary values modulo $q$ on $E\sm J$, and on each edge of $J$ give a pair of
residues whose difference is a unit. Every compatible boundary is realized by a choice from
those pairs, extending all prescribed values.
\end{thm}
\begin{proof}
A component is balanced if every cycle has positive sign. In each component switch vertices to
make a spanning tree positive. The tree columns span the module of vectors with coordinate sum
zero, as follows by elimination at the leaves. In an unbalanced component some negative edge has
coordinate sum $\pm2$, a unit, so the full component module is spanned. This includes an
unbalanced component supported on one vertex. Applied to any spanning subgraph, the same
argument gives
\[
                  r(A)=|V|-b(A)
\]
over $\F_p$ as over $\mathbb R$, where $b(A)$ counts balanced components including isolated
vertices. For the whole graph drop one row in each switched balanced component. Restriction
identifies its image with $(\Z/q\Z)^r$ and preserves ranks on reduction modulo $p$.

Consider a plane quotient of the reduced columns. We may compute it before row restriction,
inside the full column span. Modulo the span of a sublist, an unbalanced component of that
sublist disappears, while a balanced component leaves a single coordinate with the images of its
vertex vectors equal up to sign. Thus every remaining column in the ambient quotient is zero, a
coordinate multiple, or a sum or difference of two coordinates. On the two-dimensional span
choose two coordinate projections giving an isomorphism to $\F_p^2$. Only the directions
\[
                         x,\quad y,\quad x+y,\quad x-y
\]
can occur. For any subspace take $A$ to consist of all columns lying in it. Its rank loss is at
least the codimension, and the right side of \eqref{signedcount} is nondecreasing.
Theorem~\ref{counts} now gives a top selection $J$ of $hr$ columns (use the hyperplane count
alone for rank one). Rank zero is immediate.

Each $T\subseteq J$ has $|T|\le h r(T)$ by nonvanishing of its product. The matroid partition
theorem \cite{Ed} splits $J$ into $h$ independent sets, necessarily bases by size. Subtract the
contribution of the prescribed values and one origin from each pair. The residual equation is a
subset-sum problem on the chosen columns rescaled by their unit differences. Lemma~\ref{algebra}
in the reduced image gives a solution for every residual target.
\end{proof}

In particular one may prescribe the bidirection of every edge outside $J$ and then complete to
any compatible boundary. The same $J$ allows different pairs on different edges, for example
$\{0,1\}$ on some edges and $\{-1,1\}$ on the others.

The example of Proposition~\ref{examples} for $m=4$ is realized by negative loops at two
vertices and links of both signs. Thus the plane constant is exact for a certificate on signed
incidence columns. If the whole graph is balanced, switching gives ordinary incidence columns.
In any plane quotient the contracted ordinary graph has either one component on three vertices
or two components on two vertices, apart from isolates. Hence at most three directions occur and
$c_3=\fl{b/2}$ suffices. A triangle with parallel edges realizes the sharp example.

\begin{cor}\label{weighted}
One can assign integer capacities $0\le t_e<q$ to the edges and replace $|E\sm A|$ by
$\sum_{e\notin A}t_e$ in \eqref{signedcount}. Then there are numbers $0\le s_e\le t_e$ of sum
$hr$ such that the multiset with $s_e$ copies of $e$ splits into $h$ frame bases. Prescribe any
values on the edges with $s_e=0$. Every compatible boundary can be completed from any
coefficient sets on the other edges containing balanced subsets of sizes $t_e+1$.
\end{cor}
\begin{proof}
Apply the proof of Theorem~\ref{signedtheorem} to the repeated columns. For any test subspace
all copies of a column lie on the same side of the test, so the weighted hypothesis gives
precisely the required counts. Use Theorem~\ref{coefficient} in the reduced image.
\end{proof}

\begin{ex}\label{dense}
Take $q=p^a$ as in Theorem~\ref{signedtheorem}. Give every edge of $K_{4h+1}$ negative sign and
remove a matching of size $2h$. The graph is connected and contains an all-negative triangle, so
its rank is $4h+1$. It has $8h^2$ edges, meeting the last bound in \eqref{signedcount} exactly
at $A=\varnothing$. A spanning balanced subgraph is bipartite and has at most $4h^2+2h$ edges.
If all balanced components of $(V,A)$ are proper, each has cut size at least $4h-1$. Indeed a
cut with both shores of size at least two has at least $2(4h-1)-2h$ edges. For $s\ge3$, at most
$4h$ balanced components can have cut size below $4h$, since each must then be a singleton
incident with the removed matching. Summing the cuts and dividing by two gives at least $2hs-2h$
deleted edges. For $s=2$ the bound $4h-1$ suffices, and the case $s=1$ follows from the cut or
bipartite bound.

For $q=9$ this graph has 33 vertices and 512 edges. Eight fixed bases use 264 edges. All other
248 edge values may be specified before the pairs and the boundary are known. The graph does not
contain $2h$ disjoint frame bases, by counting edges.
\end{ex}

\subsection{A bound for signed graphs of bounded rank}
The argument of Section~\ref{uniform} can be made deterministic for signed
incidence columns. We use a prime-field consequence of partial lifting in
\cite[Theorem~3.1 of v1]{Strong}. It yields a bound with a smaller leading
term in rank losses $s\ge3$ when $r$ is fixed and $p$ grows.

\begin{lem}\label{signedprime}
Let $p$ be odd. Take a list of signed incidence columns over $\F_p$,
allowing repetitions, with span $V$ of dimension $1\le r\le p$.
If $\rho_p(E)\ge pr-1$, there is a top selection in $\T_p(V)$.
\end{lem}
\begin{proof}
Rank one is immediate. In higher rank choose $pr-1$ columns as in
Lemma~\ref{completebases}. The extra column completing the deficient
independent set can be a new copy of a column of $E$, since $E$ spans.
We check that the resulting $p$ bases admit a successful deletion.

For clarity, the case of the lifting criterion we need says the following.
For a union of $p$ bases in dimension at most $p$, it suffices to lift all
its nonzero proper flats to direct summands over the length-two Witt ring
of $\overline{\F}_p$, preserving inclusions. Indeed the density in a
flat $F$ is at most $p\dim F$, so its full rank meets the required lower
bound $\ce{|E'\cap F|/p}$, where $E'$ denotes this completed union.
The lifts on each chain then form a lifted flag.

Use the original integer columns over $\Z/p^2\Z$. For each sublist of
rank $j$ modulo $p$ there is a $j$-rowed minor prime to $p$, and all
larger minors vanish over the integers by the rank formula in the proof
of Theorem~\ref{signedtheorem}. Pivoting on the unit minor therefore gives
a direct summand of rank $j$. Lifting a flat by the span of its columns
preserves inclusions, and these summands remain direct summands inside
the lifted full span and after extension to the stated Witt ring.
The criterion applies. Nonvanishing on any specified labels descends to
$\F_p$. Exchange the extra copy into the deleted basis as in
Lemma~\ref{completebases}. Its complement proves the lemma.
\end{proof}

\begin{thm}\label{signedround}
Let $p$ be odd, $q=p^a$ with $a\ge2$, $2\le r\le p$, and
$t=(q-1)/(p-1)$. For a column flat $A$ of rank loss $s>0$ group the
nonzero columns in the quotient by $\Span A$ over $\F_p$ by direction.
Write $m_1(A),\ldots,m_{L_A}(A)$ for their multiplicities.
The conclusion of Theorem~\ref{signedtheorem} holds under the following
conditions on every such flat.
\begin{equation}\label{roundcount}
\begin{aligned}
 |E\sm A|&\ge h &&(s=1),\\
 |E\sm A|&\ge 2h+c_4 &&(s=2),\\
 \sum_{i=1}^{L_A}\fl{m_i(A)/t}&\ge ps-1 &&(s\ge3).
\end{aligned}
\end{equation}
For $s\ge3$ a sufficient numerical condition is
\begin{equation}\label{roundnumeric}
     |E\sm A|\ge (ps-2)t+1+(t-1)L_A,\qquad L_A\le s^2 .
\end{equation}
\end{thm}
\begin{proof}
As in the proof of Theorem~\ref{signedtheorem}, after quotienting by
a flat the columns have at most two nonzero coordinates, with equal or
opposite entries in the two-coordinate case. Up to rescaling the columns
this is again a signed incidence representation, since a single coordinate
can be represented by a negative loop. Projection onto $s$ suitable rows
is injective on the quotient span. This gives at most $s+2\binom{s}{2}=s^2$
directions. Discarding the remainder modulo $t$ in every direction loses
at most $(t-1)L_A$ labels, proving the sufficiency of \eqref{roundnumeric}.

We prove existence of a top selection by induction on rank. The first
two lines of \eqref{roundcount} suffice in ranks one and two by
Proposition~\ref{plane} and the hyperplane count. For $r\ge3$ group the
nonzero original columns by direction, forming as many disjoint groups
of length $t$ as possible in each. Take one representative per group in
a list $S$. Applying the last line to the flat of zero columns gives
$|S|\ge pr-1$.

If $\rho_p(S)\ge pr-1$, use Lemma~\ref{signedprime}. Taking the full
groups of the selected representatives realizes the $t$th power of the
product up to a nonzero scalar. This gives a top selection in $\T_q$
by the coefficient calculation in Proposition~\ref{transfer}.

Otherwise let $W$ minimize $m_S(W)+p\dim W$ in \eqref{unionnumber}.
It is nonzero and proper since the values at zero and at the full space
are at least $pr-1$. For every $X<W$, minimality gives
\[
        m_{S\cap W}(X)=m_S(X)-m_S(W)\ge p(\dim W-\dim X).
\]
Thus $S\cap W$ contains $p$ bases of $W$. Apply
Lemma~\ref{signedprime} in $W$ and take the corresponding full groups
to obtain a top product in $\T_q(W)$.

The space $W$ is spanned by original columns. The conditions
\eqref{roundcount} pass to the quotient by $W$, since every subsequent
flat comes from an original flat containing the columns in $W$ and
the final direction multiplicities are identical. Apply induction to
all original columns outside $W$, including the discarded remainders.
The lifted quotient selection is disjoint from the selected full
groups in $W$ and completes their product by \eqref{addD}. The partition
into frame bases and the boundary assertion follow as in
Theorem~\ref{signedtheorem}.
\end{proof}

\begin{cor}\label{framebases}
Under the same restrictions on $p,q,r$, put $D_s=1+(s+2)(t-1)$
for $1\le s\le r$, with $t=(q-1)/(p-1)$.
After any $d$ edge deletions the conclusion of Theorem~\ref{signedtheorem}
holds on the surviving edges if the graph originally contained at least
\begin{equation}\label{signedbases}
             h+\max\left\{d,\ce{\frac{d+(r-1)D_r}{r}}\right\}
\end{equation}
edge-disjoint frame bases. For $d\ge D_r$ this is $h+d$.
\end{cor}
\begin{proof}
Let $M$ denote \eqref{signedbases}. The survivors still span since $M>d$.
For rank loss $s$ each original basis contributes at least $s$ edges
outside the flat before the deletions. The number remaining outside is
at least
\[
        Ms-d\ge hs+(s-1)D_r\ge hs+(s-1)D_s.
\]
For the first inequality, $M-h$ dominates the affine function
$(d+(s-1)D_r)/s$ of $1/s$ at both endpoints $s=1,r$.
This proves the first two requirements since $D_2\ge c_4$. For $s\ge3$
the identity
\[
        hs+(s-1)D_s=(ps-2)t+1+(t-1)s^2
\]
gives \eqref{roundnumeric}.
\end{proof}

For example, take $r=3$, $a=2$ and $p=31$. Here $h=960$, $t=32$ and
$D_3=156$. Without deletions \eqref{signedbases} gives $1064$ bases.
The rank-loss count in \eqref{signedcount} would require $1280$ bases
to ensure its inequality at $s=3$ using only the packing. The new
criterion keeps the same plane count and applies the smaller bound
at rank loss three.

\section{Further questions}\label{questions}

For $p=2,3$ and $a\ge2$, does the certificate formula of Theorem~\ref{two}
remain valid in the presence of arbitrarily many smaller cyclic factors?
The question is already meaningful for a third cyclic factor of order $q/p$.

Another question is how far one can lower the counts in codimension at least three while
retaining the equivalence in Theorem~\ref{local}. The plane examples leave these counts
untouched. Even in rank two, determining the exact number of generating sets for coverage in the
range $d<c_{\rm all}$ of \eqref{curveeq} requires information beyond the top coefficient.

It remains to decide whether $c_n(p)=p$ for all sufficiently large odd
primes at each fixed $n\ge4$. The completion argument charges one extra
basis for each missing degree. To reduce that cost one needs information
about which products can be added simultaneously.

For arbitrary $n$, what is the best possible exponent in Theorem C?
Even a better estimate for $s=p-1$ would improve the guaranteed fraction of
the top degree after removing one of $p$ input bases.

\subsection*{Acknowledgment}
An earlier version of the prime-field part was titled
\emph{Additive bases in fixed dimension and the number of attainable sums}.
OpenAI's ChatGPT assisted with developing and checking arguments and
preparing the manuscript. The level construction and the formulation
of the interval covering lemma are due to the sources cited in
Sections~\ref{filtration} and~\ref{progressions}, respectively.

\end{document}